\documentclass[11pt,a4paper]{article}
\usepackage[top=21mm,bottom=23mm,left=25mm,right=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Peaks and switches in the Epstein and Davenport--Heilbronn heat pencils},pdfauthor={Dale James Raymond}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\begin{center}
{\LARGE Peaks and switches in the Epstein and\\[2pt]Davenport--Heilbronn heat pencils\par}
\vspace{7pt}
{\large Dale James Raymond}\quad{\small Melbourne, Australia}\\[2pt]
{\small 8 December 2026\quad$\cdot$\quad Version 1.4.0\quad$\cdot$\quad
\href{https://orcid.org/0009-0001-1682-8529}{ORCID 0009-0001-1682-8529}}
\end{center}
\begin{abstract}
Near an ordinary double zero of an affine heat pencil, the parameters for which the pair is nonreal at fixed heat satisfy a convex sign condition. A nonconstant ordinary landing branch has at most one stationary point. The maximum threshold on a segment is its first common-interlacing heat under the normalisations given below.

For discriminant $-15$, the Epstein threshold has two successive peaks on the segment restoring the nonprincipal ideal class. The last pair is identified at every ordinate up to weight $0.951816\ldots$. At the Epstein midpoint the threshold is differentiable with positive slope.

In the quartic-character pencil modulo five, the Davenport--Heilbronn midpoint is a corner minimum. Exactly two reflected weights attain the global maximum $0.24399651613\ldots$. A further pair takes over at $|\mu|=0.459752\ldots$, at reflected ordinates on the two descents.
\end{abstract}
\section{Two pencils and three threshold theorems}
Use the physical coordinate $s=(1+iz)/2$ and the heat equation $H_t=-H_{zz}$.
The threshold $\Lambda$ is the least heat from which all zeros are real. A
\emph{landing} is the arrival of a conjugate pair on the real axis. It is ordinary
if $H=H_x=0$ and $H_{xx}\ne0$. A pair is \emph{last} if its landing heat equals
the threshold for the entire zero set.
\begin{theorem}[Geometry of an affine heat pencil]\label{thm:geometry}
On a connected ordinary landing graph over an interval, every strict superlevel
set of the landing time is an interval. On a convex parameter domain the
corresponding superlevel sets are convex. A nonconstant branch on a line has
at most one stationary point, a strict maximum. At an interior stationary
point of such a branch the heated endpoints have a common real zero and opposite spatial
derivatives in sign.

For equal-degree real polynomial endpoints with positive leading coefficients,
or for the normalised entire endpoints of Section~\ref{sec:interlacing-law},
the supremum of the thresholds on a segment is its first common weak
interlacing heat, whenever that supremum is finite. For a continuous threshold
it is a maximum. If the tail stays uniformly real and simple and all last landings are ordinary and finite in number, a strict interior minimum occurs exactly when two active branches have opposite slopes.
\end{theorem}
\clearpage
Put  $\mathbb K=\mathbb Q(\sqrt{-15})$, let $\chi_d$ denote the real primitive character of discriminant $d$, and set $A=\zeta_{\mathbb K}=\zeta L(\cdot,\chi_{-15})$, $D=L(\cdot,\chi_{-3})L(\cdot,\chi_5)$. The two ideal-class partial zetas are $F=(A+D)/2$ and $K=(A-D)/2$. Thus
\[
 Q_e=F+eK=\tfrac{1+e}{2}\zeta_{\mathbb K}
               +\tfrac{1-e}{2}L(\cdot,\chi_{-3})L(\cdot,\chi_5),\quad -1\le e\le1 .
\]
The principal Epstein function is the midpoint, and $[0,1]$ is the restoration
half of the segment. Write $H_e(0,z)=s(s-1)c_0^{-s}\Gamma(s)Q_e(s)$ with
$c_0=2\pi/\sqrt{15}$. The symbol $\tau_j$ denotes a marked landing near
physical position $j$. Evenness gives its reflection at $-j$.
\begin{theorem}[The restoration curve]\label{thm:main}
Let $c=0.55180848615294\ldots$ be the transverse crossing of $\tau_{30}$ and $\tau_{247}$, and let $e_{.122}=0.95181601897859435\ldots$ be the descending solution of $\tau_{247}(e)=0.122$. The threshold for the entire zero set is
\[
 \Lambda(e)=
 \begin{cases}
 \tau_{30}(e),&0\le e\le c,\\
 \tau_{247}(e),&c\le e\le e_{.122}.
 \end{cases}
\]
The unique maximum on $[0,1]$ is $M=0.31324711021555\ldots$, attained on the first branch. At $c$ the two branches give a strict local minimum with distinct one-sided slopes. The unique maximum on $[c,1]$ is $h_p=0.22902629836607\ldots$, attained on the second branch at $p_2=0.65233039620013\ldots$. For every $.122\le t\le .20$, the coefficients $e\in[0,1]$ whose zeros are all real at heat $t$ form $[e_t,1]$, where $\tau_{247}(e_t)=t$ on the descending branch.
\end{theorem}
At the midpoint $\Lambda'(0)=0.1078017447144\ldots$ on the full pencil.
The other Euler endpoint has a central landing above $0.4685208351$.
Thus the distinction between the half-segment and the whole segment affects the maximum.

For the quartic character $\chi$ modulo five with $\chi(2)=i$, use the
real normalisation of its completed $L$-function in Section~\ref{sec:dh-family}.
Call its heat flow $\mathcal D_\chi(t,z)$. The other endpoint is
$\mathcal D_\chi(t,-z)$. Their half-sum $E$ and half-difference $O$ give the
pencil $P_\mu=E+\mu O$. Reflection exchanges the endpoints and fixes the
Davenport--Heilbronn midpoint.
\begin{theorem}[The Davenport--Heilbronn pencil]\label{thm:dh}
The global maximum of $\Lambda_{\rm DH}$ on $[-1,1]$ is
$h=0.2439965161300572513\ldots$. Precisely $\mu=\pm\mu_*$ attain it, where
$\mu_*=0.1832641026557317410\ldots$. At $+\mu_*$ the sole multiple zero is
the ordinary double at $480.84585212570729\ldots$; reflection gives the
other. The full threshold near each peak is its analytic landing branch.

Write $v=|\mu|$. The globally last landing is $\tau_{481}(v)$ on
$[0,\mu_\times]$ and $\tau_{-11827}(v)$ on $[\mu_\times,.46]$, with the
positions reflected for negative $\mu$. At $\mu_\times\simeq0.45975275316921$
the two pairs tie at heat $t_\times\simeq0.211486060245838$
(the rational bounds are in Proposition~\ref{prop:regional}). Both are decreasing
there. At the midpoint both reflected landings are last and
\[
 \Lambda_{\rm DH}(\mu)=\Lambda_{\rm DH}(0)+s_*|\mu|+O(\mu^2),
 \qquad .14536<s_*<.14537.
\]
Thus $(-.46,.46)$ contains two smooth strict maxima and three corners.
Only the midpoint corner is a minimum.
\end{theorem}
Corollary~\ref{cor:pure} gives unconditional all-ordinate bounds for the pure
endpoints, namely $t\ge0.2439965$ for both quartic characters and $t\ge0.122$ for
$\zeta_{\mathbb K}$, in the same physical normalisation.

\clearpage
For example, $\Lambda(.91)=.16477929667463439498\ldots$. The equations $H_e=(H_e)_x=0$, with the branch identification in Theorem~\ref{thm:main}, specify the threshold exactly. The decimals abbreviate rational enclosures for these solutions. Section~\ref{sec:warm-comparison} proves the branch comparison through heat $1/5$ and Section~\ref{sec:global-cold} continues it to $0.122$.

The physical coordinate $x=2T$ follows the Rodgers--Tao and Polymath convention
\cite{rt,polymath}. In the conventional ordinate $T$, the function
$G(\tau,T)=H_e(4\tau,2T)$ satisfies $G_\tau=-G_{TT}$, so its threshold is
$\Lambda(e)/4$. By de Bruijn's theorem, once all zeros are real they remain
real at every higher heat \cite{debruijn}.

For the Riemann kernel, Newman proved the existence of the threshold \cite{newman}, Rodgers and Tao proved its nonnegativity \cite{rt}, and Polymath developed effective approximations to the positive-heat flow \cite{polymath}. Andrade, Chang and Miller determine Newman constants in several function-field families \cite{acm}. B\'etermin, \v{S}amaj and Trav\v{e}nec follow mergers of critical zeros numerically as the aspect ratio of a rectangular lattice varies \cite{bst}. Here the discriminant is fixed. Varying the ideal-class coefficient makes it possible to identify both the collision and the interval on which it is last among zeros at every height.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{curve.pdf}
\caption{The solid curve gives $\Lambda(e)$ through $e_{.122}$. The dashed curve follows $\tau_{247}$ to the tie at $b$ in the cylinder of Section~\ref{sec:cold-cylinder}. Lines interpolate between tabulated branch centres. At right, the bars show the coefficients with only real zeros at heat $9/40$. The second bar continues to $e=1$. The dots mark $5/9$ and $7/9$, and the cross marks their midpoint $2/3$, which has a nonreal pair.}
\label{fig:family}
\end{figure}

$D$, the endpoint at $e=-1$, is an entire Dirichlet product and the
common completion retains the factors $s(s-1)$ there. In particular it has
unheated zeros at $z=\pm i$. Section~\ref{sec:additional-hills} quantifies
the consequence. The two pencils share the Euler-endpoint description, while
only the character pencil has the parameter reflection $\mu\mapsto-\mu$.
\section{Ordinary landings in affine heat families}
\label{sec:shape}
Let $H(p,t,z)=F(t,z)+\sum_{j=1}^d p_jK_j(t,z)$, where the coefficient functions are holomorphic in $z$, real on the real axis and real analytic in $t$. Suppose $H_t=-H_{zz}$. An ordinary landing is a real solution of $H=H_x=0$ with $H_{xx}\ne0$. The determinant of the derivative of $(H,H_x)$ in $(t,x)$ is then $-H_{xx}^2$, so the landing time and position are analytic functions $\tau(p),X(p)$ near the given parameter.

\begin{lemma}[A sign window for an ordinary landing]\label{lem:window}
Near an ordinary landing there are a fixed closed real interval $I$, a sign $s$, a convex parameter neighbourhood $\mathcal V$ and a heat interval $J$ with the following property. For each $t\in J$ the parameters in $\mathcal V$ at which the isolated pair is nonreal form the convex set
\[
 \{p\in \mathcal V:\tau(p)>t\}
 = \mathcal V\cap\bigcap_{x\in I}\{p:sH(p,t,x)>0\}.
\]
On an interval supporting a single connected graph of ordinary landings in an affine pencil, each strict superlevel set of its landing time is an interval (possibly empty). On a convex domain supporting such a graph in several parameters, its strict superlevel sets are convex.
\end{lemma}

\begin{proof}
Choose a small conjugation-invariant disc about the collision, with real diameter $I$, containing exactly the double zero. At both ends of $I$ the sign of $H$ is $s=\operatorname{sign}H_{xx}$ at the landing. Shrink $\mathcal V$ and $J$ so the endpoint signs persist and Rouch\'e's theorem keeps two zeros in the disc, counted with multiplicity. Those zeros are nonreal exactly when $H$ has the indicated strict sign throughout $I$. Each inequality is affine in $p$.

To identify the heat side, write the Weierstrass factorisation in the disc as a nonvanishing factor times $(z-\alpha)^2-D$. At a double zero the heat equation gives $D_t=2$. On shrinking the neighbourhood, $D$ is negative precisely below $\tau(p)$. This proves the displayed equality. The fold calculation below proves the interval assertion along a whole ordinary graph, where the isolating disc can change. Restricting the graph to each line segment proves the last assertion.
\end{proof}

For the derivative calculation write $H=F+eK$ along a line. In the restoration family $K=A-F$ after completion and heating.

\begin{lemma}[The ordinary fold]\label{lem:fold}
Along an ordinary landing, $\tau'=K/H_{xx}$. If $\tau'(p)=0$, then
\begin{equation}
 X'(p)=-\frac{K_x}{H_{xx}},\qquad
 \tau''(p)=-\left(\frac{K_x}{H_{xx}}\right)^2.
 \label{eq:fold-identity}
\end{equation}

Every stationary point of a nonconstant connected ordinary branch is a strict maximum. Such a branch has at most one stationary point.
\end{lemma}

\begin{proof}
Differentiating $H(e,\tau,X)=0$ gives $K-H_{xx}\tau'=0$. At stationarity the derivative of $H_x(e,\tau,X)=0$ is $K_x+H_{xx}X'=0$. The derivative of the first identity then gives $H_{xx}\tau''=K_x X'$. If also $K_x=0$, the four quantities $F,K,F_x,K_x$ vanish at this fixed time and position. These fixed values solve the landing equations for all nearby coefficients. Local uniqueness and analytic continuation make the connected branch constant. Otherwise \eqref{eq:fold-identity} gives a strict maximum. Two strict stationary maxima would force an intervening stationary minimum. A nonconstant branch is thus strictly monotone, or strictly increasing up to its sole stationary point and strictly decreasing thereafter.
\end{proof}

In several parameters there is a further restriction at a stationary landing. If $\nabla \tau(p_*)=0$, set $b_j=(K_j)_x/H_{xx}$ at its time and position. Applying \eqref{eq:fold-identity} in every direction and polarising gives
\[
                 D^2\tau(p_*)=-bb^{\mathsf T}.
\]
All $K_j$ vanish at this collision. At the same time and position, $H_x$ also vanishes for every nearby $p$ in $b\cdot(p-p_*)=0$. Local uniqueness fixes the landing there. If $b\ne0$, these parameters form a flat ridge of local maxima. The second derivative normal to the hyperplane is strictly negative and remains so locally. If $b=0$, the entire local graph has fixed time and position. In particular a single ordinary branch in $d\ge2$ cannot have an isolated interior maximum on an open parameter domain.

The same identity gives a geometric description of the peak. At an interior stationary coefficient $p$, the two endpoint functions $F$ and $A$ vanish at the same real position. Thus every member vanishes at that position and heat. On a nonconstant branch $K_x\ne0$ and the derivative is $(H_e)_x=(e-p)K_x$, so exactly the member with coefficient $p$ has a double zero. The endpoint slopes there are $F_x=-pK_x$ and $A_x=(1-p)K_x$, both nonzero. If $x_F(t)$ and $x_A(t)$ are these endpoint zeros, implicit differentiation in heat gives $x'_F=F_{xx}/F_x$ and $x'_A=A_{xx}/A_x$. Consequently
\[
 (x_A'-x_F')X'(p)=-\frac{1}{p(1-p)} .
\]
The endpoint zeros thus cross at different speeds.

Suppose that real-rootedness persists at higher heat, that at a threshold there are finitely many multiple zeros, all ordinary doubles, and that outside a fixed compact set all zeros stay real and simple for nearby times and parameters. Then the threshold is locally the maximum of the active landing times. Section~\ref{sec:uniform-tail} gives the required uniformity at positive heat for the restoration family. To see this, enclose each distinct double zero in a small disc of multiplicity two. In that disc the local quadratic factor has the form $(x-\alpha)^2-d$, with $d=0$ and $\partial_t d=2$ at the landing. The latter equality follows by differentiating the factorisation and using $H_t=-H_{xx}$. The roots are nonreal just below their landing and real just above it. The uniform simple-zero tail leaves only finitely many other zeros to consider. Each stays real in its own conjugation-invariant count-one disc; the compact complement stays zero-free. This proves the maximum formula. 

In $d$ parameters, a strict interior minimum of a finite ordinary envelope occurs exactly when the convex hull of the active gradients contains zero in its interior in $\mathbb R^d$. If it does, the maximum of their directional derivatives has a positive minimum on the unit sphere, so the envelope increases at least linearly in every direction. Otherwise a separating hyperplane supplies a nonzero direction in which all active slopes are nonpositive. Along that ray a branch with zero slope is constant or has a strict maximum at the initial point. Finiteness keeps inactive branches below the threshold nearby. This proves the criterion and shows that at least $d+1$ active gradients are needed.

\begin{proposition}[Interior minima and symmetric midpoints]\label{prop:local-envelope}
Let $H(p,t,x)=F(t,x)+pK(t,x)$ be a real analytic pencil satisfying $H_t=-H_{xx}$. At a finite threshold $(p_0,t_0)$ assume that the zeros outside a fixed compact set stay real and simple for nearby parameters and heats. If the finitely many active multiple zeros are ordinary doubles and at least one is present, write $d_j$ for the slope of the landing time at the $j$th double. Then the threshold has a strict local minimum precisely when
\[
                  \min_j d_j<0<\max_j d_j .
\]
If reflection in the midpoint $p_0$ preserves the zero sets up to a fixed spatial reflection, put $s=\max_j|d_j|$. For $s>0$ the threshold is $t_0+s|p-p_0|+O((p-p_0)^2)$. For $s=0$ it has a strict local maximum if all active landing graphs are nonconstant, and is locally constant otherwise.
\end{proposition}
\begin{proof}
The threshold near $p_0$ is the maximum of the finitely many active landing times. Its left derivative is their smallest slope and its right derivative their largest. A zero-slope branch is locally constant or has strictly negative second derivative by the fold identity. These facts give the first assertion, including its necessity if an extreme slope is zero. Reflection permutes the active graphs and negates their slopes, so their largest and smallest slopes are $s$ and $-s$. The same fold identity gives the assertion when $s=0$.
\end{proof}

\begin{proposition}[A transverse triple landing]\label{prop:triple-landing}
Assume the compactness and tail hypotheses of Proposition~\ref{prop:local-envelope}. Suppose that at $(p_0,t_0)$ there is one triple zero $x_0$, every other multiple zero is ordinary, and $K(t_0,x_0)\ne0$. Define $a=H_{xxx}(p_0,t_0,x_0)/6$ and $b=K(t_0,x_0)$. Then
\[
 \Lambda(p_0+v)=t_0+\frac{|b/a|^{2/3}}{\sqrt[3]{32}}|v|^{2/3}+O(|v|).
\]
\end{proposition}
\begin{proof}
Write $v=q^3$, $x=x_0+qy$ and $t=t_0+q^2u$, with $q$ real of either sign. Analyticity and $H_t=-H_{xx}$ give
\[
 (aq^3)^{-1}H(p_0+q^3,t_0+q^2u,x_0+qy)
          =y^3-6uy+b/a+O(q)
\]
analytically in $(q,u,y)$ on bounded sets. At $q=0$ the double root satisfies $y_0^3=b/(2a)$ and $u_0=y_0^2/2$. The Jacobian determinant of the rescaled equation and its $y$ derivative with respect to $(u,y)$ is $-36y_0^2\ne0$. The implicit function theorem gives an ordinary landing at $t_0+q^2(u_0+O(q))$. The third local root is simple and real there, as follows from the simple root $-2y_0$ of the limiting cubic and the real implicit function theorem. The local pair is nonreal immediately below the landing and real immediately above. Any other ordinary landing moves by $O(q^3)$ and lies strictly below it for $q\ne0$ small. Compact stability for the other simple zeros and the uniform tail identify this landing with the full threshold.
\end{proof}

Higher multiplicities require separate hypotheses. The heat pencil
\[
                   x^4-12tx^2+12t^2+p
\]
has a strict minimum at a single quadruple zero. Solving for $x^2=6t\pm\sqrt{24t^2-p}$ gives threshold $\sqrt{p/24}$ for $p\ge0$ and $\sqrt{-p/12}$ for $p<0$. A triple landing can also be tangent to the parameter direction. The pencil $x^3+(p-6t)x$ has threshold $p/6$.

The number of peaks can be arbitrarily large. Let $R$ be a monic polynomial with simple real roots $r_1,\ldots,r_m$ in $(0,1)$ and heat $R(x)(x-e)$ by $\exp(-t\partial_x^2)$. At $e=r_j$ its double root is ordinary at heat zero, and the other roots are simple. At every other $e$ all roots are simple and real at zero, hence at some earlier heat as well. Real-root preservation then gives a strict threshold maximum of height zero at each $r_j$. A common translation of heat puts all these peaks at positive heat. At fixed heat, the possible disconnected intersections of polynomial pencils with the real-rooted locus have also been studied by Kostov \cite{kostov}.

\subsection{The first common-interlacing heat}\label{sec:interlacing-law}
\begin{proposition}[The segment maximum and a common interlacer]\label{thm:common-interlacer}
At a fixed heat let $A$ and $B$ be real entire functions of order at most one. Suppose $A(0),B(0)>0$ and that, whenever the two endpoints have only real zeros, the continuous argument of $A(iy)/B(iy)$, starting at zero, stays bounded for $y\ge0$. Suppose also that a real-rooted endpoint has infinitely many zeros on each half-axis. Write its real zeros on each half-axis in order of increasing distance from zero, with multiplicities. The following are equivalent.
\begin{enumerate}
\item Every $(1-p)A+pB$, $0\le p\le1$, has only real zeros.
\item Both endpoints have only real zeros. On each half-axis and at every rank $k\ge1$, the two closed gaps between zeros of ranks $k$ and $k+1$ have a point in common.
\end{enumerate}
The common gap points together with zero form a weak interlacer normalised at the origin. If these hypotheses hold at every heat under consideration and the real-rooted heats of each member form the closed ray $[\Lambda(p),\infty)$, the least heat admitting this common interlacer equals $\sup_{0\le p\le1}\Lambda(p)$ whenever that supremum is finite and belongs to the heat range. For a continuous threshold the supremum is a maximum.
\end{proposition}
\begin{proof}
Fix the heat. Let $n(v)$ be the signed count of the zeros of $A$ minus those of $B$ from zero to $v$, reversing the sign when integrating to the left, and evaluate at cuts avoiding endpoint zeros. The gap condition is equivalent to $|n(v)|\le1$ at every such cut. Indeed a difference of at least two puts the $(k+1)$st zero of one list strictly before the $k$th of the other for some $k$, and every such strict separation supplies a cut.

If every mixture is real-rooted, the number of roots between zero and $v$ can change only at a mixture vanishing at $v$. All mixtures are positive at zero and their values at $v$ depend affinely on $p$. A crossing of $v$ therefore occurs for at most one interior weight, where the parameter derivative is nonzero. A root of multiplicity $m\ge2$ there would produce nonreal roots on at least one side. Indeed the real local equation for $p$ as a function of $x$ has a nonzero leading term of order $m$. Thus the crossing is simple and the count changes by at most one. Continuity of the other roots in the compact interval follows from isolating discs.

Conversely assume $|n|\le1$. In the upper half-plane choose the logarithm of $A/B$ real at the origin by continuity. The real genus-one products and integration by parts give, for $z=x+iy$ and a real constant $c$,
\[
               \Im\log \frac{A(z)}{B(z)}
          =cy-\int_{\mathbb R}n(v)\frac{y}{(v-x)^2+y^2}\,dv .
\]
Indeed the signed reciprocal zero sum converges on each half-axis by boundedness of $n$, so the exponential corrections of the canonical factors contribute only a real linear term to the logarithm. The other terms are obtained by integrating $\log(1-z/v)$ against $dn(v)$, whose integration-by-parts boundary terms vanish. The bound on the argument along $iy$ forces $c=0$ since the integral is bounded by $\pi$. Its absolute value is strictly less than $\pi$ since $n$ vanishes near the origin. The quotient consequently avoids the negative real axis in the upper half-plane and, by conjugation, in the lower half-plane. This proves the equivalence. Intersecting the closed real-rootedness rays proves the assertion about heat.
\end{proof}

For polynomials of the same degree and the same leading sign, the corresponding unanchored common-interlacer criterion is due to Fell~\cite[Theorem~$2'$]{fell} and Dedieu~\cite[Theorem~2.1]{dedieu}. See also the corrigendum~\cite{dedieuerr}. A genus-one normalisation matters for entire functions. The functions $e^z\cos z$ and $e^{-z}\cos z$ have identical zeros, while their midpoint $\cos z\cosh z$ has nonreal zeros. On the restoration segment $0\le e\le1$ both endpoints are even and positive on the imaginary axis by the positive class-kernel calculation. On the reflected Davenport--Heilbronn segment the even part is strictly positive on that axis and the odd part is purely imaginary. Indeed on $u\ge0$ the first theta coefficient of the even kernel dominates the rest in absolute value. Using $n^2-1\ge3(n-1)$ bounds the ratio of the remaining terms to the first by $(1-e^{-3\pi/5})^{-2}-1<1$. Integrating against the positive hyperbolic cosine proves the assertion. The endpoint arguments then stay between $-\pi/2$ and $\pi/2$.

The gap points define an entire interlacer if desired. Their counting function
differs from either endpoint count by a bounded amount on each half-axis, so
the genus-one product over the separators, with a factor $z$ at zero, converges.
For the two pure character endpoints and their subsegments the positive real
part on the imaginary axis is shared by every endpoint in that subsegment.
At positive heat the successive high-ordinate rectangles in
Section~\ref{sec:uniform-tail} give infinitely many real zeros on each half-axis.
For the full character segment, heat zero, if the endpoints are real-rooted,
has the same infinitude by the zero count for primitive Dirichlet $L$-functions.
At negative heat the pure endpoints already fail reality by Dobner's theorem.
In particular, the first common-interlacing heats on $[0,1]$ and $[c,1]$
for restoration are $M$ and $h_p$, and on the full reflected character
segment the first heat is $h$. These conclusions, the window lemma, the fold
identity and Proposition~\ref{prop:local-envelope} prove Theorem~\ref{thm:geometry}.

\begin{corollary}[Finite simplices]
Suppose that a finite set of entire endpoints has positive values at the
origin and satisfies the order, zero-list and bounded-argument hypotheses
of Proposition~\ref{thm:common-interlacer} pairwise. Every convex mixture
has only real zeros if and only if the endpoints have a common weak interlacer
normalised at zero. The supremum of the thresholds on the simplex is therefore
the first such heat, subject to the same heat-range hypotheses.
\end{corollary}
\begin{proof}
Necessity on each edge gives pairwise intersection of the closed gaps of
any given rank on each ray, hence their common intersection. For sufficiency
fix $z$ in the upper half-plane and choose the continuous arguments of all
endpoints starting at their positive values at zero. The quotient proof bounds
every pairwise argument difference strictly between $-\pi$ and $\pi$.
The finitely many arguments therefore have diameter less than $\pi$.
All endpoint values lie in a common open half-plane bounded by a line
through zero, so every convex mixture is nonzero there. Conjugation and
intersection of the real-rooted heat rays finish the proof.
\end{proof}

\section{The restoration peaks and their zero ranks}
The two maxima in Theorem~\ref{thm:main} have different locations in the zero set. The first is the landing near $x=30$ at $p_1=0.14397171061450\ldots$ and $M=0.31324711021555\ldots$. It is the unique maximum over $[0,1]$. The landing near $247$ reaches its peak at $p_2=0.65233039620013\ldots$ and $h_p=0.22902629836607\ldots$, the unique maximum over $[c,1]$. At
\[
 c=0.55180848615294\ldots,\qquad h_c=0.22415472248902\ldots,
\]
the decreasing $30$ branch and the increasing $247$ branch have the same landing time. Their opposite slopes account for the corner. All three conclusions use the all-ordinate comparison in addition to the local fold calculation. The principal Epstein endpoint has $h_0=\Lambda(0)=0.30527071302430\ldots$, so the first interior peak lies strictly above it.

\begin{proposition}[First common-interlacing heats]\label{prop:interlacing}
For each of the segments in the table, the endpoint functions have only
real zeros and admit a common weak interlacer precisely from the indicated
heat onwards. At that heat the indicated positive zeros coincide. Ranks
are counted with multiplicity in the order of the endpoint functions.
\end{proposition}

\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Endpoints & First heat & Positive zero ranks & Common physical $x$\\
\midrule
$H_0,H_1$ & $M$ & $7,\ 8$ & $30.29442824\ldots$\\
$H_c,H_1$ & $h_p$ & $132,\ 133$ & $246.79801973\ldots$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
Fix the heat and write the even endpoint functions as $P_j(u)$ with
$u=x^2$, $j=0,1$. When their zeros in $x$ are real, let
$\lambda_{j,1}\le \lambda_{j,2}\le\cdots$ be the squared zero lists, counting
multiplicities in $u$. A common weak interlacer chooses a separator
between successive roots of both lists at each rank. It exists exactly
when
\[
  \max(\lambda_{0,k},\lambda_{1,k})\le\min(\lambda_{0,k+1},\lambda_{1,k+1})\qquad(k\ge1).
\]
A choice of separators $s_k$ gives an odd entire interlacer in $x$ with zeros $0$ and $\pm\sqrt{s_k}$. Its product converges since $s_k\ge \lambda_{0,k}>0$ and $\sum_k1/\lambda_{0,k}<\infty$.
Both normalising factors $P_j(-1)$ are positive, since the class kernels give
$H_e(t,i)>0$ for every restoration coefficient $e\in[0,1]$ (Section~\ref{sec:witness}).

The theta integral of Section~\ref{sec:witness} gives order at most one
in $x$, hence at most $1/2$ in $u$. Each zero list is infinite.
The theta integral tends to zero along the real $x$-axis by the
Riemann--Lebesgue lemma, whereas a nonzero entire function of order at
most $1/2$ in $u$ with finitely many zeros would be a polynomial.
The canonical products are
$P_j(-1)\prod_k(\lambda_{j,k}-u)/(1+\lambda_{j,k})$. Truncate both products after
$n$ roots. The leading coefficients have the same sign, and the first
$n-1$ common separators interlace both truncations. The finite common-interlacing criterion
\cite{fell,dedieu,dedieuerr,csinterlace}, in the two-polynomial form of
\cite[Lemma~2.2]{mssinterlace}, makes every
convex combination real-rooted. Each combination has constant nonzero
sign on $u<0$. Local uniform convergence and Hurwitz's theorem give
only nonnegative zeros for the entire mixtures.

Conversely, suppose every mixture has only nonnegative zeros in $u$.
At a cut $y>0$ avoiding the two endpoint lists, affinity allows at most
one coefficient at which a root meets $y$. At such a coefficient the
parameter derivative is nonzero. A root of multiplicity $m\ge2$ would
give a local equation $e-e_0=C(u-y)^m(1+O(u-y))$, $C\ne0$, with fewer
than $m$ real solutions on one side. Thus a cut can be crossed only by
one simple root. Whenever the cut is zero-free, a contour enclosing $[0,y)$
and meeting the positive real axis at $y$ has locally constant count by
Rouch\'e's theorem. All roots lie in $[0,\infty)$, so the counts below the cut
at the two endpoints differ by at most one. This gives the separator inequalities. For either segment the
first common-interlacing heat is consequently its maximum threshold.

At $M$ the numbers of positive zeros below $30.28$ are $6$ and $7$ for
$H_0,H_1$, and each function has one zero in $(30.28,30.31)$. At $h_p$
the counts below $246.78$ are $131$ and $132$ for $H_c,H_1$, with one
further zero of each in $(246.78,246.82)$. The common zero at each
stationary fold therefore fixes the seventh separator at $M$ and the
132nd separator at $h_p$. The seventh separator inequality fails
throughout $[h_0,M)$. Up to heat $.31$ the cut $x=30.31$ has counts $6,8$.
From $.31$ to $M$ the velocity of the eighth $H_1$ zero exceeds that
of the seventh $H_0$ zero by more than $8.8$, and the two meet at $M$.
The rank counts and the velocity bounds are enclosed in the interlacing
checks of the supplement.
\end{proof}

\paragraph{Horizontal sections.}
At a fixed heat let $\mathcal A(t)=\{e\in[0,1]:\Lambda(e)\le t\}$. Let $e_{30}^{+},e_{30}^{-}$ be the increasing and decreasing inverse branches of $\tau_{30}$. Denote the corresponding inverses of $\tau_{247}$ by $e_{247}^{+},e_{247}^{-}$. For $\tau_{247}$ the increasing inverse starts at the switch $c$, and the decreasing inverse continues to $e_{.122}$. Inverting the two certified curves and adjoining the all-real interval on their right gives the following exact sections.
\begin{center}
\begin{tabular}{ll}
\hline
Heat & All-real coefficients \\
\hline
$0.122\le t<h_c$ & $[e_{247}^{-}(t),1]$\\
$t=h_c$ & $\{c\}\cup[e_{247}^{-}(t),1]$\\
$h_c<t<h_p$ & $[e_{30}^{-}(t),e_{247}^{+}(t)]\cup[e_{247}^{-}(t),1]$\\
$h_p\le t<h_0$ & $[e_{30}^{-}(t),1]$\\
$t=h_0$ & $\{0\}\cup[e_{30}^{-}(t),1]$\\
$h_0<t<M$ & $[0,e_{30}^{+}(t)]\cup[e_{30}^{-}(t),1]$\\
$M\le t$ & $[0,1]$\\
\hline
\end{tabular}
\end{center}
Within $t\ge0.122$ there are exactly two ranges of disconnected sections, $[h_c,h_p)$ and $[h_0,M)$. For example, at $t=9/40$ the left component runs from $0.55018342\ldots$ to $0.56140278\ldots$ and the right component starts at $0.73331377\ldots$. These intervals place $5/9$ and $7/9$ in different components, with $2/3$ in the intervening gap.

The table also gives different rates at which the components meet or appear. At heat $h_c+\epsilon$ the new component has width
\[
 e_{247}^{+}(h_c+\epsilon)-e_{30}^{-}(h_c+\epsilon)
 =\left(\frac{1}{\tau'_{247}(c)}-\frac{1}{\tau'_{30}(c)}\right)\epsilon+O(\epsilon^2).
\]
The coefficient is between $12.79978$ and $12.79980$, by the two slope enclosures. At a smooth peak $p$, the gap containing $p$ at heat $\tau(p)-\epsilon$ has width
\[
 \sqrt{\frac{8}{-\tau''(p)}}\,\sqrt{\epsilon}+O(\epsilon^{3/2}).
\]
Indeed $u=(e-p)\sqrt{(\tau(p)-\tau(e))/(e-p)^2}$ is an analytic coordinate at $p$. Its inverse at $u=\pm\sqrt{\epsilon}$ gives the two gap boundaries, and the even powers cancel in their difference. The leading coefficients lie in $(3.12861,3.12864)$ at the first peak and $(2.71459,2.71463)$ at the second.

\section{Proof for the Davenport--Heilbronn pencil}\label{sec:dh-family}
Let $\chi$ be the primitive quartic character modulo five with $\chi(2)=i$. In the wide coordinate $s=(1+iz)/2$ put
\[
 \kappa=\frac{\sqrt{10-2\sqrt5}-2}{\sqrt5-1},\quad
 \gamma_5(s)=(5/\pi)^{(s+1)/2}\Gamma((s+1)/2),\quad
 \mathcal D_\chi(0,z)=(1-i\kappa)\gamma_5(s)L(s,\chi).
\]
Let $\mathcal D_\chi(t,z)$ be its heat deformation and put
\[
 E(t,z)=\tfrac12(\mathcal D_\chi(t,z)+\mathcal D_\chi(t,-z)),\qquad O(t,z)=\tfrac12(\mathcal D_\chi(t,z)-\mathcal D_\chi(t,-z)).
\]
The segment is $P_\mu=E+\mu O$ for $-1\le\mu\le1$. The functional equation makes $\mathcal D_\chi$ real on the real axis. The midpoint $E$ is the Davenport--Heilbronn completion in the normalisation of \cite[Theorem~2.2 and Remark~2.4, version~2]{dh}. Write $t_*=\Lambda_{\rm DH}(0)$ and $x_*>0$ for its certified last collision. Here $\Lambda_{\rm DH}(\mu)$ denotes the threshold of $P_\mu$.

\subsection{The midpoint corner}
\begin{proof}
Put $a_n+ib_n=(1-i\kappa)\chi(n)$ and
$\Theta_c(v)=\sum_{n\ge1}n c_n\exp(-\pi n^2v/5)$. The odd-character theta transformation gives
\[
 \begin{aligned}
 E(t,x)&=8\int_0^\infty e^{tu^2+3u}\Theta_a(e^{4u})\cos(xu)\,du,\\
 O(t,x)&=-8\int_0^\infty e^{tu^2+3u}\Theta_b(e^{4u})\sin(xu)\,du .
 \end{aligned}
\]
On the full rational collision rectangle of \cite[Theorem~2.2]{dh}, the sign certificate gives $6\cdot10^{-82}<O<8\cdot10^{-82}$, $4.5\cdot10^{-81}<E_{xx}<5\cdot10^{-81}$. Dividing the unrounded enclosures gives the bounds in Theorem~\ref{thm:dh} for $s_*=O(t_*,x_*)/E_{xx}(t_*,x_*)$. The calculation sums the theta series through $n=32$ at $u=j/512$, $0\le j\le1024$, using 650-bit ball arithmetic. The supplement bounds the analytic error in each derivative at the corner by $10^{-138}$ and propagates the derivatives across the rectangle with the heat equation. A second quadrature uses step $1/224$ and a shifted-contour bound on the variation across the rectangle.

Lemma~\ref{lem:fold} gives $\tau_{481}'(0)=s_*>0$. Reflection takes $P_\mu(t,-z)$ to $P_{-\mu}(t,z)$, so the negative collision lands at $\tau_{481}(-\mu)$. Either branch gives a lower bound for the threshold. For equality it remains to account for all other zeros.

At $\mu=0$ all unmarked zeros are real from heat $23/100<t_*$ until the marked quartet lands \cite[Theorem~8.4, Corollary~8.9 and Sect.~9, version~2]{dh}. Each unmarked zero at $t_*$ is simple. Indeed, isolate a putative multiple zero $r$ of multiplicity $k\ge2$ in a disc and set $S(t)=\sum_j(z_j(t)-r)^2$ for its $k$ zeros, with multiplicity. The argument principle and $E_t=-E_{zz}$ give
\[
 S'(t_*)=2\operatorname{Res}_{z=r}(z-r)E_{zz}(t_*,z)/E(t_*,z)=2k(k-1).
\]
But $S(t_*)=0$ and $S(t)\ge0$ just below $t_*$, which rules out this positive derivative. Section~\ref{sec:dh-tail} proves that outside a fixed compact set all zeros remain simple and real uniformly for nearby $\mu,t$. On the compact remainder, disjoint count-one discs preserve the simple real zeros and the complement of the zero discs stays zero-free. Only the two ordinary landings remain. Real-root preservation gives $\Lambda_{\rm DH}(\mu)=\max\{\tau_{481}(\mu),\tau_{481}(-\mu)\}$ locally. Since $\tau_{481}'(0)>0$, this is $\tau_{481}(|\mu|)$ after shrinking the interval.
\end{proof}

The common-zero characterisation also locates two stationary DH landings. Solving $E=O=0$ near $x=480.84585212570729\ldots$ gives heat $h=0.2439965161300572513\ldots$. At this common zero $\mu_*=-E_x/O_x=0.1832641026557317410\ldots$ makes $P_{\mu_*}$ double. An interval contraction for $(E,O)$ and the fold identity give $-0.82<\tau_{481}''(\mu_*)<-0.80$; the proof and rational boxes are in the supplement. Reflection gives the second ordinary branch maximum at $-\mu_*$. The resulting bound is $\Lambda_{\rm DH}(\pm\mu_*)\ge h$. Section~\ref{sec:dh-regional} identifies both branches throughout the segment and determines their regional priority. Section~\ref{sec:dh-global} supplies the exterior comparison needed for equality.

A separate rational test gives the size of the rise away from the midpoint. At $(\mu,t,x)=(0.1833,0.24399,480.84585)$ the supplement encloses
\[
          -1.26\cdot10^{-166}< (P_{\mu,x})^2-P_\mu P_{\mu,xx}
                              <-1.24\cdot10^{-166}.
\]
An entire function of order at most one, real with only real zeros, satisfies the opposite weak inequality, by logarithmic differentiation of its Hadamard product. Here the order bound follows from the super-exponential theta decay, also after multiplication by $e^{tu^2}$. Thus $\Lambda_{\rm DH}(\pm0.1833)>0.24399$. This test requires no assignment of a last pair at those weights.

For any positive $b$ the clamped threshold $\max\{b,\Lambda_{\rm DH}\}$ is continuous on the segment. A nonreal zero below threshold persists in a small disc. At positive heat strictly above threshold the zeros are simple, and the uniform simple-real tail of Section~\ref{sec:dh-tail} gives stability on the compact remainder. Section~\ref{sec:dh-index} also records a conditional description of the minimum.

\subsection{The two continued DH branches and their first regional switch}
\label{sec:dh-regional}
Use the three radii $X=399987/16=24999.1875$, $Y=1576421/8=197052.625$ and $Z=7999979/8=999997.375$. For each radius $\rho$ define $\Lambda_\rho(\mu)$ as the infimum of those $t$ for which all zeros with $|\Re z|\le \rho$ are real at \emph{every} heat $u\ge t$. The condition at subsequent heats matters because a nonreal zero could otherwise enter the cylinder through a vertical side. The following results use the wide coordinate $x=2\,\Im s$ on the real axis.

\begin{proposition}[The marked peaks and the regional switch]\label{prop:regional}
The positive collision of Theorem~\ref{thm:dh} continues as a single ordinary landing $\tau_{481}(\mu)$ on $[-1,1]$. The negative collision has time $\tau_{481}(-\mu)$, and $\tau_{481}(\mu)>\tau_{481}(-\mu)$ for every $0<\mu\le1$. The maximum of $\tau_{481}$ is attained only at $\mu_*$. The regional maximum on the complete coefficient segment satisfies
\[
 \max_{|\mu|\le1}\Lambda_\rho(\mu)=h,
 \qquad \{\mu:\Lambda_\rho(\mu)=h\}=\{-\mu_*,\mu_*\}\quad(\rho=Y,Z).
\]
At each of these weights the indicated collision is the sole last multiple zero even in the cylinder of radius $Z$.

There is an ordinary landing $\tau_{-11827}(v)$ near physical position $-11826.816$ for $.456\le v\le .46$. For $v=|\mu|$,
\[
 \Lambda_Y(\mu)=
 \begin{cases}
 \tau_{481}(v),&0\le v\le\mu_\times,\\
 \tau_{-11827}(v),&\mu_\times\le v\le .46 .
 \end{cases}
\]
For negative $\mu$ the indicated positions reflect. For increasing positive weight the first switch after the peak is transverse, at
\[
 \begin{aligned}
 .45975275316920&<\mu_\times<.45975275316922,\\
 .211486060245837&<t_\times<.211486060245839.
 \end{aligned}
\]
Both one-sided derivatives there are negative. On $(-.46,.46)$ the threshold $\Lambda_Y$ consequently has exactly two smooth strict maxima and three corners. Only the midpoint corner is a local minimum. At $\mu=\pm .46$ the full threshold is strictly greater than both original marked landing times.
\end{proposition}

\begin{proof}
For the continuation solve $P=P_x=0$ in $(x,t)$. Its Jacobian has rows
$(P_x,-P_{xx})$ and $(P_{xx},-P_{xxx})$. The supplement covers the parameter segment by 1,001 closed cells centred at $-1+i/500$, each of half-width $.001$. A square of radius $.005$ about the corresponding $(x,t)$ centre contains a unique solution for every parameter of the cell. For a fixed invertible approximate inverse $C$, the interval bound on $\|I-CJ\|_\infty$ is less than $.158$ throughout every square. The displacement at the centre divided by $1-\|I-CJ\|_\infty$ is less than $.00345$. A check on each of the 1,000 joins puts its boundary solution in both adjacent squares. Every square gives $P_{xx}>0$. The published midpoint box and the stationary box are each strictly inside their respective squares, which identifies the branch through both. Lemma~\ref{lem:fold} makes $\tau_{481}$ strictly increasing up to $\mu_*$ and strictly decreasing thereafter. On $0<\mu\le .18$ the inequality $\tau_{481}(\mu)>\tau_{481}(-\mu)$ follows from this increase. The joined enclosures on $.18\le\mu\le1$ give $\tau_{481}(\mu)-\tau_{481}(-\mu)>.05058$.

At the fixed heat $h$ scale both components by $e^{\eta x}$, writing $A=e^{\eta x}E$ and $B=e^{\eta x}O$. A multiple zero of a member requires $W=AB'-A'B=0$. A shifted theta quadrature and a ball-arithmetic discrete Fourier transform enclose the spatial Taylor coefficients through degree 33 at half-unit centres on $[0,25000]$. On the terminal intervals the tests exclude simultaneous vanishing of $A+\mu B$ and $A'+\mu B'$ by $|A|>|B|$, $|A'|>|B'|$, or $0\notin W$, except on the band $[480.80,480.89]$. On that band $W''>0$; at the certified common zero $W=W'=0$. It is the sole possible multiple zero there, and $O_x\ne0$ determines its weight. Reflection accounts for the negative half.

The two sides $\Re z=\pm X$ are zero-free for all $|\mu|\le1$, $.20\le t\le .80$ and $|\Im z|\le3$. On the positive side the supplementary wall check proves
\[
 -\Re\{e^{.392z}P_{\pm1}(t,z)\}>10^{-6}
\]
for each endpoint. Affinity and reflection prove the assertion. The shifted theta integral is evaluated at $t=.5$, with degrees 50 in $t-.5$ and 72 in the hyperbolic cosine for the imaginary ordinate. The truncation and quadrature allowance together is less than $1.001\cdot10^{-16}$. Section~\ref{sec:dh-tail} places every zero between the horizontal sides and gives a global threshold ceiling below $.77$.

At $h>t_*$ the midpoint has only simple real zeros. Vary $\mu$ at fixed heat. Inside the rectangle the total multiplicity is constant, so the count of nonreal zeros can change only at a real multiple zero. At either of the two exceptional parameters the local landing time has a strict maximum at $h$. Thus the two roots are real on both sides in parameter and at the contact. It follows that every regional zero is real at heat $h$ for every weight.

For fixed weight the number of nonreal conjugate pairs inside the rectangle is nonincreasing with heat. At a real zero $r$ of multiplicity $m$ the rescaling $z=r+\sqrt{\delta}\,w$, $t\mapsto t\pm\delta$, gives, up to a nonzero factor and division by $\delta^{m/2}$, the limiting polynomial $e^{\mp\partial_w^2}w^m$. Forward in heat its $m$ roots are distinct and real. Backward in heat they are distinct and purely imaginary apart from zero when $m$ is odd. Conjugation and small disjoint root discs give exactly $\lfloor m/2\rfloor$ pairs lost at the event. A multiple nonreal zero preserves its local count with multiplicity. The zero-free boundary and compactness give the stated monotonicity throughout the interval. Hence every regional zero is real from $h$ onwards. At $\pm\mu_*$ the marked pair is nonreal just below $h$, while at every other weight all regional zeros are simple at $h$ and remain real for some interval below it. This proves the maximum and its equality cases for $X$. To pass to $Y$, the extended real-axis checks in Section~\ref{sec:dh-index} exclude every additional real multiple at $h$ up to 197,060. At $\Re z=Y$, a separate shifted-quadrature check gives
\[
 \Re\{e^{.39238z}P_{\pm1}(t,z)\}>2.24\cdot10^{-25}
 \quad (|\Im z|\le5/4,\ .20\le t\le.56)
\]
for both endpoints. The error allowance is below $1.001\cdot10^{-40}$. Affinity and reflection give both zero-free walls. All zeros lie inside the horizontal sides by the Euler bound. From $.56$ onwards the entire family is real-rooted by the independent fixed-heat comparison in Section~\ref{sec:dh-tail}. The same weight homotopy at $h$ and the forward heat argument prove the assertion at $Y$. For radius $Z$ the supplement encloses the peak-heat real-axis data up to one million, using the shifted theta integral on four interlaced grids. Their union has spacing $1/8$. The interval interpolation excludes every additional real multiple zero on $[197060,1000000]$ for every weight. At $\Re z=Z$ a separate check gives both endpoints a strictly positive real part after scaling by $e^{.39264z}$, throughout $.20\le t\le.56$ and $|\Im z|\le5/4$. It follows by the same argument that the two original peaks, and only those weights, attain the regional maximum for $Z$.

At the reference midpoint heat $h$ every zero is simple and real. To find
the first switch inside the wall of radius $Y$, enclose the midpoint and its
derivative on each real-axis cell. Every cluster that can contain a zero has
a strictly signed derivative and opposite boundary signs. This gives the
exact total multiplicity inside the wall. At each lower heat in
Appendix~\ref{app:census}, enclose values on a $1/32$ mesh by interpolation
from validated $1/8$ samples. Strict signs shared by both ends of a parameter
interval persist throughout it by affinity. The deficit between the reference
count and the resulting number of distinct sign changes bounds the number of
nonreal roots, with multiplicities.
On the first row $\tau_{481}(v)$ and $\tau_{481}(-v)$ are above the anchor, using up both possible pairs. On rows two through six $\tau_{481}(v)$ lies above the anchor and accounts for the only possible pair. On the last row both $\tau_{481}(v)$ and $\tau_{-11827}(v)$ exceed the anchor. Their positions lie in disjoint intervals, including at the equality of their heats. Thus these two landings use up both pairs. The inequalities on the marked branch follow from its sole maximum and directed endpoint bounds. For $\tau_{-11827}$ the supplement verifies a short ordinary graph meeting the isolated four-equation solution, checks its lower heat bound and shows that $\tau_{481}'-\tau_{-11827}'<0$ on the entire last row. This proves the formula up to both closed endpoints. At the tie the two positive absolute positions are $481.124270986689\ldots$ and $11826.815748299686\ldots$. The slopes at the positive parameter lie in $(-.244,-.242)$ and $(-.057,-.055)$.

There is a separate one-point check of the failure of the two-branch formula at full height. At $v=.46$, $t=.21145$, $x=11826.8155$ put $G=e^{.392x}P_{-v}$. The verifier encloses $G_x^2-GG_{xx}$ in $(-2.188,-2.187)\cdot10^{-7}$. The Laguerre inequality and reflection give
\[
 \tau_{481}(-.46)<.078<.21142<\tau_{481}(.46)<.21144<.21145<\Lambda_{\rm DH}(.46).
\]
This conclusion also holds at the reflected weight.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{dh_curve.pdf}
\caption{At left, the full threshold through $|\mu|=.46$ (Proposition~\ref{prop:regional} and Theorem~\ref{thm:dh}). Circles mark the two peaks and the dot marks the DH midpoint. Lines interpolate between enclosed branch values. At right, the two tangents at the positive switch are drawn on expanded scales. The pair at negative position takes over on the right because its landing time decreases more slowly.}
\label{fig:dh-curve}
\end{figure}

Section~\ref{sec:dh-cold} extends the first-switch formula to the full zero set. It uses an additional calculation at a single heat below both last branches throughout the relevant weight interval.

\subsection{An exact test for global priority at the two DH peaks}
\label{sec:dh-index}
At heat $h$ the midpoint $E$ has only simple real zeros. Form the real meromorphic function $g=-E/O$ at this heat, taking the quotient after analytic cancellation of common zeros. Each fixed root contributes a real zero factor independent of the parameter. The remaining real roots at weight $v$ are precisely the real solutions of $g(x)=v$. For instance the common zero at the positive stationary peak is simple in $E$ and $O$. At that point $g(r_*)=\mu_*$ but $g'(r_*)=-P_{\mu_*,xx}/(2O_x)\ne0$. It is a crossing of a fixed and a moving root. This explains why it contributes no nonreal pair at the peak heat.

\begin{proposition}[A finite real-axis count at the peak heat]\label{prop:index}
For $0<v\le1$ write $\nu_h(v)$ for the number of nonreal conjugate pairs of $P_v(h,\cdot)$, counted with multiplicity. At a real critical point $r$ of $g$ with finite value, let $m_r$ denote the order of $g-g(r)$. Give a local maximum the pair $(\epsilon_r,b_r)=(1,2)$, a local minimum $(-1,0)$ and an odd-order stationary point $(0,1)$. Then
\[
 \nu_h(v)=
 \sum_{0<g(r)<v}\epsilon_r
 -\frac12\sum_{g(r)=v}(m_r-b_r),
\]
where both sums are over real critical points. In particular
\[
 \Lambda_{\rm DH}(\mu_*)=h \quad\Longleftrightarrow\quad \nu_h(\mu_*)=0 .
\]
For this test only $1000000<|r|<8.61\cdot10^8$ can contribute. The stronger equality $\max_{|\mu|\le1}\Lambda_{\rm DH}(\mu)=h$ holds if and only if $g$ has no real critical point with value in $(-1,1)$. For that whole-segment test it suffices to examine $1000000<|r|<3.68\cdot10^{10}$.
\end{proposition}

\begin{proof}
There are no parameter-dependent losses through infinity by Section~\ref{sec:dh-tail}. Near a real critical point the moving roots are described by $g(x)-w=a(x-r)^m(1+O(x-r))$, $a\ne0$. As the weight crosses $w$ upwards, the number of local real roots changes from two to zero at a maximum and from zero to two at a minimum. At odd order there is one real root on either side. At equality itself all $m$ coalescing roots are real. Thus the change in the number of nonreal pairs across the level is $\epsilon_r$, and the change from just below to the level itself is $-(m-b_r)/2$. The stationary levels under consideration are finite in number: they give actual real multiple zeros for a member, so the explicit tail bounds restrict their positions to a compact interval. After cancellation $g$ is nonconstant and meromorphic there. Its derivative has only finitely many zeros on that compact interval. The midpoint has no critical level at zero, since its zeros are simple. Starting with $\nu_h(0)=0$ and adding these changes gives the formula, also for simultaneous contacts and $v=1$. A collision off the real axis preserves the number of nonreal roots locally, counted with multiplicity.

Real-root preservation and the marked lower bound prove the first equivalence. For the second, an interior critical value forces nonreal roots of the moving local factor on at least one parameter side. Conversely, without an interior critical value the count from the midpoint remains zero on the open segment on both sides. Local uniform convergence gives reality at the endpoints. The certified axis comparison excludes all reduced critical points of relevant value up to $X$, including at the two fixed crossings. The original axis test reaches 25,000. A second shifted-contour transform, now with shift $.39238$, period 262,144 and degree 36, excludes every real multiple zero on $[25000,100000]$ and its reflection for all weights. Each terminal interval passes a value, derivative or determinant exclusion. A further scan uses the same 89-node interpolation as the warm comparison in Section~\ref{sec:dh-tail}. It excludes real multiples throughout $[100000,197060]$ and its reflection, for every weight and the complete enclosure of $h$. The four interlaced transforms in the proof of Proposition~\ref{prop:regional} extend the real-multiple exclusion through 1,000,000. The quantitative tail bounds give the two outer cutoffs.
\end{proof}

Section~\ref{sec:dh-global} establishes both equalities by counting the zeros in complete bands. Consequently $\nu_h(v)=0$ for every $0<v\le1$ and the reduced quotient has no stationary value in $(-1,1)$. The signed formula is an alternative criterion when a full band count is unavailable.

There is also an endpoint version of the whole-segment test. If the two pure endpoints $\mathcal D_\chi(h,x),\mathcal D_\chi(h,-x)$ have only real zeros, let $n_+(y),n_-(y)$ count the zeros of $\mathcal D_\chi(h,\cdot)$ on $(0,y]$ and $[-y,0)$, with multiplicities. All members are real-rooted at $h$ if and only if $|n_+(y)-n_-(y)|\le1$ at every positive cut avoiding endpoint zeros. The supplement proves this by applying the genus-one product to the quotient $\mathcal D_\chi(h,z)/\mathcal D_\chi(h,-z)$. Its argument in the upper half-plane is the Poisson integral of the signed count, with the possible linear term eliminated by the first theta coefficient. This criterion uses two ordered endpoint lists. Proposition~\ref{prop:index} does not require prior knowledge of endpoint reality.

\paragraph{Structure of an interior global maximiser.}
Every interior weight has positive threshold. Indeed its bare function is a linear combination of two distinct primitive Dirichlet $L$-functions with both coefficients nonzero. Theorem~1.2 of Booker and Thorne, with its correction \cite{bookerthorne,bookercorrection}, gives a zero in $\Re s>1$. A small disc about that off-line zero retains a zero at positive heat. There is a second full-height consequence on the wings. The continued positive-position branch has its unique descending heat-zero at
\[
 v_0=0.87916691971785465852\ldots.
\]
The supplement isolates this weight by solving $EO_x-E_xO=0$ at $t=0$, recovering the weight and matching the existing graph. Strict decrease after $\mu_*$ gives $\tau_{481}(v)\le0$ for $v_0\le v\le1$, with $\tau_{481}(1)<-.124$. Interior positivity now implies $\Lambda_{\rm DH}(\mu)>\tau_{481}(|\mu|)$ for every $v_0\le|\mu|<1$. At the pure endpoints the same strict inequality follows from nonnegativity.

The positive-heat continuity argument gives continuity on the open segment. At its endpoints the bare Dirichlet completions belong to the extended Selberg class, up to a nonzero constant, so their thresholds are nonnegative by Dobner \cite{dobner}. Clamped continuity for every positive clamping value gives continuity on the closed segment. If all nontrivial zeros of $L(s,\chi)$ lie on the critical line, reflection and nonnegativity give $\Lambda_{\rm DH}(-1)=\Lambda_{\rm DH}(1)=0$. Under this same hypothesis the endpoints are the only global minimisers, and continuity gives ranges $[0,h]$ on the closed segment and $(0,h]$ on its interior.

Unconditionally the full maximum $H$ is attained and $H\ge h>t_*$. If an interior weight $v$ attains $H$, there is a multiple zero there, by positive-heat simplicity at infinity and compact stability. In fact every such contact is an ordinary stationary double. All members have only real zeros at $H$ and $E(H,\cdot)$ has only simple zeros. If $O(H,r)\ne0$ at a multiple zero, the real equation $-E(H,x)/O(H,x)=v$ there has order at least two and produces nonreal roots on at least one parameter side. Thus $E(H,r)=O(H,r)=0$. Since $E_x\ne0$ and $E_x+vO_x=0$, also $O_x\ne0$. Divide the pencil by its common factor $x-r$ locally. A repeated root in the quotient would give exactly the same contradiction, since the coefficient of $v$ in that quotient is nonzero at $r$. This leaves an ordinary double on a local landing graph $\tau$ with $\tau'=0$ and $\tau''<0$. There are finitely many active doubles by the positive-heat tail, and each of their branches has a strict maximum at $v$. Their local maximum is the threshold, so $v$ is an isolated strict maximiser. The all-height comparison in Theorem~\ref{thm:dh} fixes $H=h$ and identifies its two maximisers.

\subsection{The global maximum on the Davenport--Heilbronn segment}
\label{sec:dh-global}

\begin{proof}[Proof of the global maximum in Theorem~\ref{thm:dh}]
Proposition~\ref{prop:regional} proves reality of all zeros at $h$ inside $|\Re z|\le999997.375$ for the entire segment. Within that cylinder it isolates precisely the multiple zeros asserted here, at the two indicated weights. It suffices to prove simplicity and reality everywhere outside an overlapping boundary. In the conventional coordinate $s=1/2+r+iT$, the wide ordinate is $x=2T$. The bare zero strip and de Bruijn contraction in Section~\ref{sec:dh-tail} place every zero in $|r|<5/8$ at $h$.

Put $\mathcal N_5=(5T/(2\pi))^{1/2}$, $\ell_5=\log \mathcal N_5$, $\beta=\pi/4$, $M=M_h$ as in Section~\ref{sec:dh-tail}, and $d_1=1-i\kappa\mu$. The Gram ordinates $T_j$ are the successive solutions of
$\arg(d_1M(1/2+iT_j))=j\pi$, on the continuous branch given by $\log\Gamma$ in the right half-plane. The phase derivative is greater than six on the finite band. The ordinates depend on $\mu$.

Use the whole-segment peak indices $a,b$ in Appendix~\ref{app:census}. For all weights the first face lies in
$499993.747<T_a<499993.839$, well inside the low cylinder, and the last lies in $50\,670\,749<T_b<50\,670\,750$.
On the two long sides $r=\pm5/8$, the analytic two-wave model
$d_1M(s)+\overline{d_1}M(1-s)$ and the actual function lie in a common open disc excluding zero. On each end face they lie in a common rotated open half-plane. The supplement proves the bounds for the complete coefficient interval, including the endpoints. The left face has normalised real-part clearance greater than $.5078$, and the two long sides have clearance greater than $.1027$. The upper face belongs to the joint prime-phase comparison below. Straight-line homotopy preserves the boundary winding. The gamma model has one simple real zero between each pair of consecutive Gram ordinates, by equality of its two wave moduli only on $r=0$ and strict increase of their phase there. Thus the actual band contains exactly $b-a$ zeros with multiplicities.

It remains to account for this entire integer by real zeros. At $T_j$, the sign of the actual function is $(-1)^j$ provided its signed value divided by $2|d_1M(1/2+iT_j)|$ is positive. The paired smoothed approximate functional equation of Section~\ref{sec:dh-tail} writes this value, with certified error, as
\[
 \Re\sum_{n\ge1} c_n
 \exp\!\left[-\tfrac12v_n-\tfrac12h\ell_5 v_n+\tfrac14h v_n^2
       -i(T_j+h\pi/8)v_n\right] F(\ell_5-v_n),
 \qquad v_n=\log n,
\]
where $F(y)=\tfrac12\operatorname{erfc}(-y/(2\sqrt{.1}))$.
The $c_n$ repeat the five residues $(0,1,w,-w,-1)$, with
$w=(\kappa+i\mu)/(1-i\kappa\mu)$. This real expression is affine in $\Re w,\Im w$. Consequently it suffices to certify the vertices of any rectangle containing their range, with the analytic errors included uniformly.

The finite sign calculation checks the entire physical range in $Y=T+h\pi/8$ across both end faces. Directed bounds cover the Gaussian cutoff, freezing the coefficients on closed intervals, truncation and rounding. Fourier interpolation evaluates the finite sum, and a bound on the interpolation remainder gives a lower bound between the evaluations. On the whole segment the smallest certified lower bound exceeds $.02203$ in normalised units. Hence the signs at all $T_j$ alternate. Each open interval $(T_j,T_{j+1})$ contains a real zero. Since there are $b-a$ such intervals and exactly $b-a$ zeros with multiplicities, every interval contains one simple real zero. This equality also excludes every nonreal zero in the rectangle.

\paragraph{Error budget for the finite Fourier calculation.}
The two principal DH bands use the following error budget. Write
$\Delta=1/8$ for the mesh in $Y$, $m=2^{17}$ for the transform length,
$k_0=16384$ for the Dirichlet cutoff and $v_n=\log n$. A block has
width $4096$. On a closed block, interval bounds enclose the variation of
each amplitude about its stored value. The proof separately deducts the
paired approximate-functional-equation error, the error in the gamma
logarithmic derivative and Gaussian cutoff, the omitted Dirichlet tail,
and the freezing error. The Fourier calculation is applied to the
remaining trigonometric sum. Its coefficient mass is less than $8$ at
each vertex of the coefficient rectangle.

On each block, the frequency $m v_n/(16\pi)$ is spread across the
twelve neighbouring integer modes by Lagrange interpolation. Arb, at
104-bit precision, encloses the rotation factors, the twiddles and each
stored interpolation weight with component error below $10^{-13}$.
The sum of the absolute weights is less than $2.1$. For every required
output, the error per unit mass in spreading the frequency is bounded by
\[
 g=\frac{\sqrt2\,[2\pi(1/8+5/m)]^{12}}{12!}
            \prod_{j=0}^{5}(j+\tfrac12)^2<4.323\,10^{-6}.
\]
This follows by applying the real interpolation remainder to sine and
cosine. Two real vertex functions are packed into one complex transform.
The sum of the absolute input contributions before bin addition is below
$34$. IEEE~754 binary64 round-to-nearest arithmetic gives
$u=2^{-53}$. Each bin receives at most $q=2k_0\cdot12$ contributions.
Sequential summation contributes less than $34qu/(1-qu)<2\,10^{-9}$.
For the explicit radix-two butterflies, normalise each output error by
the sum of the magnitudes of its input leaves. The tabulated twiddle
error and the rounded complex operations give an error factor at most
$3\,10^{-13}$ per stage. The resulting absolute error is at most
$34[(1+3\,10^{-13})^{17}-1]$, in addition to the input error. The
block phases are products of tabulated unit phases selected by the bits
of the block index. Their error, the rounding in the packed inputs,
the FFT, underflow and the final interpolation arithmetic together
contribute less than $10^{-6}$. The reference build disables
reassociation and floating-point contraction.

Let $S_j$ be the sampled frozen sum and $A_n$ an upper bound for the
absolute coefficient at index $n$. The cubic interpolant on four
successive nodes is bounded below on the central cell by the smaller
endpoint value minus one eighth of the larger absolute central second
difference. Deduct its remainder
$9\Delta^4\sum_{n\le k_0}A_n v_n^4/(16\cdot4!)$.
When this test fails, the smallest Bernstein coefficient of the
degree-seven interpolant on eight nodes gives another lower bound
after deducting $11025\Delta^8\sum_{n\le k_0}A_n v_n^8/(256\cdot8!)$.
The cubic test amplifies input errors by at most $1.5$ and the
degree-seven test by less than $2.1$. Besides the base gridding
deduction $8g$ (or the smaller actual mass times $g$), the computation
subtracts $0.0003$. This covers the additional $1.1\cdot8g$ and
$10^{-6}$ just derived. Thus a positive lower bound applies to the
whole closed cell. It gives the prescribed sign of the heated function
where a Gram ordinate falls in that cell. The cold-band exceptions
are treated separately in the proof. The independent peak check
on $|\mu|\le.185$ uses $\Delta=1/4$, $m=2^{16}$, $k_0=4096$ and
coefficient mass below $6$, with the same $0.0003$ allowance.
For the remaining infinite range take $\mathcal N_5\ge6350$. Up to $n=65536$, write $n=m2^i3^j$ with $(m,6)=1$. On a Gram face the signed real part is bounded below by the real part of the $m=1$ polynomial in the two prime phases minus the sum of the moduli of the other polynomials. A $64\times64$ phase grid with the two second-derivative remainders encloses the entire torus. The supplement gives the successive closed $\mathcal N_5$ intervals, the vertical-side comparison and the first end face. The real-axis signs and the band count then continue to the earlier all-height comparison at $\mathcal N_5\ge121000$. Reflection $P_\mu(h,-z)=P_{-\mu}(h,z)$ covers negative ordinates. The two physical bands and the low cylinder overlap.

Real-zero preservation extends reality from $h$ to every later heat. The marked double has a nonreal pair immediately below $h$, giving equality at each claimed weight. At any other weight all zeros at $h$ are simple. The heat-uniform simple-real tail of Section~\ref{sec:dh-tail} reduces stability to a compact set. Disjoint simple-root discs there and conjugation give reality slightly below $h$, proving strict inequality. The same argument, isolating the sole double in a separate disc, identifies the full threshold locally with its ordinary landing branch. All comparisons in this proof are independent of a critical-line hypothesis for the pure endpoints.
\end{proof}

An independent finite-band count on $|\mu|\le.185$ reaches conventional ordinate $430\,500\,000$, where the one-prime tail already proves simplicity. The second row of Appendix~\ref{app:census} gives its indices, count and signed clearance.

There is a consequence for the set of coefficients at a heat just below $h$. Compactness and uniqueness of the two maxima confine every member with a nonreal zero to disjoint neighbourhoods of $\pm\mu_*$. Within them the ordinary landing formula applies. Thus for every sufficiently small $\delta>0$ the weights with a nonreal zero at $h-\delta$ form exactly two reflected open intervals. Each has width
\[
 \sqrt{8/(-\tau_{481}''(\mu_*))}\,\sqrt{\delta}+O(\delta^{3/2}).
\]
This follows by inverting the analytic local coordinate
$(\mu-\mu_*)\sqrt{(h-\tau_{481}(\mu))/(\mu-\mu_*)^2}$. Proposition~\ref{prop:regional} gives the separate, regional location of the first switch on the descent. Theorem~\ref{thm:dh} makes the lower-heat comparison over all ordinates.

\subsection{The full threshold through the first switch}
\label{sec:dh-cold}
\begin{proof}[Proof of the all-ordinate switch in Theorem~\ref{thm:dh}]
It suffices to prove that every zero exterior to the wall $|\Re z|=197\,052.625$ is simple and real at $t_0=0.2114$, uniformly for $|\mu|\le.46$. Indeed Proposition~\ref{prop:regional} certifies that this wall is zero-free at every heat from $t_0$ through $.56$. On that compact heat interval a common simple-real tail confines all possible nonreal zeros to a fixed compact set. The qualitative estimate in Section~\ref{sec:dh-tail} suffices here; the supplementary uniform bound gives margin greater than $.9942$ for $\log \mathcal N_5\ge100$. A nonreal pair cannot cross the wall. At a real multiple zero the local heat expansion used in Proposition~\ref{prop:regional} can only decrease the number of nonreal pairs as heat increases. Disjoint zero discs and compactness therefore preserve exterior reality up to $.56$, after which the whole pencil is real-rooted. The regional threshold exceeds $t_0$ on the entire weight interval: $\tau_{481}(v)\ge\min(\tau_{481}(0),\tau_{481}(.46))>.21142$ by the unique-maximum branch and the endpoint enclosures. It follows that the full and regional thresholds agree.

For the exterior comparison use the paired functional equation at $t_0$. The lower index in the cold row of Appendix~\ref{app:census} falls in $98\,503.995<T_a<98\,504.052$ for the entire coefficient interval, so its face is inside the wall. The upper face lies in $453\,645\,981<T_b<453\,645\,982$, in the interval $19000<\mathcal N_5<19001$. Comparing on the two terminal faces and the long sides as in Theorem~\ref{thm:dh} gives exactly as many zeros as Gram gaps in the band. At the entrance the transverse clearance exceeds $.8699$ and the long sides have clearance greater than $.0954$.

Alternating signs again account for the full count. At this colder heat some fixed Gram ordinates need separate treatment. The interval transform first encloses the signed central-line arithmetic sum at every point of the mesh and between its nodes for the enclosing rectangle of coefficient values. For every cell where that lower bound fails, the verifier encloses all possible Gram indices, including variation of $\arg d_1$. Across the closed weight subintervals in Appendix~\ref{app:census}, direct enclosures of the natural Gram ordinate and its signed value give a lower bound greater than $.001816$. Thus successive natural Gram ordinates have opposite strict signs throughout the band.

A second calculation at each exceptional index avoids solving for the Gram ordinate. It gives a single dyadic $S$ for all $|\mu|\le.46$ with signed value $(-1)^m P_\mu(t_0,2S)>0$ and
\[
    |\arg(d_1M_{t_0}(1/2+iS))-m\pi|<\pi/2 .
\]
The two endpoint signs suffice at this fixed ordinate by affinity. The smallest displaced margin exceeds $.1252$. The phase inequality orders these witnesses strictly with their neighbours. Either calculation supplies a distinct real zero in each successive open interval. Equality with the argument-principle count proves simplicity and reality throughout this band.

For $19000\le \mathcal N_5\le600002$ the high-ordinate comparison retains the joint phases of 2 and 3. At mesh points requiring refinement it also retains the phase of 7, grouping by $n=m2^i3^j7^k$ with $(m,42)=1$. The verifier bounds the angular interpolation remainders, the full first face, the long sides and all arithmetic and contour tails, uniformly for $.21139\le t\le.21141$. From $\mathcal N_5=600000$ onwards the absolute two-wave comparison has relative error below $.736$. Together these enclosures cover every higher ordinate, and reflection gives the negative half. Proposition~\ref{prop:regional} now gives the stated formula, both slopes at the switch and the list of extrema and corners. The two last pairs at the positive tie land near $+481.12427$ and $-11826.81575$. A separate two-variable interval contraction at the exact weight $.46$ refines the last point of the $\tau_{-11827}$ graph to $x=-11826.81556996557944\ldots$ and a heat within $7\cdot10^{-15}$ of $0.21147221916967$; its box lies in the preceding continuation box for $\tau_{-11827}$.
\end{proof}

\section{Two tests at rational ordinates}\label{sec:witness}
A small independent calculation detects the initial rise without counting zeros across a large height range. For $q_0(m,n)=m^2+mn+4n^2$ and $q_1(m,n)=2m^2+mn+2n^2$, write $r_j(k)$ for the number of integral representations of $k$ by $q_j$. In the common normalisation of \cite{q15}, the two heated class functions are
\[
 U_j(t,x)=\int_0^\infty e^{tu^2}\cos(xu)
 \sum_{k\ge1}2c_0 k\,r_j(k)e^{3u}(c_0 k e^{2u}-2)e^{-c_0 k e^{2u}}\,du .
\]
In particular $H_e=U_0+eU_1$; taking one or two $x$ derivatives inserts $-u\sin(xu)$ or $-u^2\cos(xu)$ in place of the cosine.

In fact $H_e(t,iv)>0$ for every $0\le e\le1$ and all real $t,v$. To see this, put $y=c_0 e^{2u}>8/5$.
Apart from a common positive factor, the kernel of class $j$ is
$\sum_{k\ge1} k r_j(k)(ky-2)e^{-ky}$. The nonprincipal form has minimum $2$.
For the principal form $r_0(1)=2$ and $r_0(4)=6$. If $y\ge2$ every term is
nonnegative. For $8/5\le y<2$ the term at $k=4$ dominates the negative term
at $k=1$, since
\[
 \frac{(2-y)e^{3y}}{4y-2}\le \frac{e^{24/5}}{11}<12.
\]
The quotient decreases on this interval by logarithmic differentiation.
Every other term is nonnegative. Both kernels are therefore strictly positive,
and $\cos(ivu)=\cosh(vu)>0$ proves the claim.

For a real entire function $f$ of order at most one with only real zeros, the canonical product gives $f'^2-ff''\ge0$ on the real line. Away from its zeros, division by $f^2$ gives the sum of the inverse squared distances to the zeros, counted with multiplicities. The double-exponential decay of the theta kernels gives the required order bound for every fixed real heat. Set $t=5/16$, $x=303/10$ and $\mathcal L(e)=H_x^2-HH_{xx}$. Six class entries determine this quadratic exactly. Rational interval evaluation gives
\[
\begin{aligned}
 225743&<10^{20}[e^2]\mathcal L<225745,\\
 -11&<10^{20}\mathcal L(.112)<-10, &
 -8&<10^{20}\mathcal L(.171)<-7 .
\end{aligned}
\]
Convexity puts $\mathcal L$ below its negative endpoint chord. Thus $\Lambda(e)>5/16$ throughout $[.112,.171]$. At $e=1/7$ the sign can be seen directly. In units of $10^{-11}$ the intervals for $(H,H_x,H_{xx})$ are $(3,5),(12,16),(5000,5500)$, so the scaled Laguerre expression is at most $16^2-3\cdot5000=-14744$. This single-ordinate calculation proves a strict increase over the principal endpoint without locating the pair.

The short checker enumerates $k\le128$ and evaluates the even full-line trapezoidal sum at $u=j/128$, using symmetry and $0\le j\le512$. Its integers enclose the elementary functions on the grid with denominator $2^{192}$. The error allowance of $10^{-52}$ per class entry includes lattice truncation, the omitted integral and quadrature. The contour estimate and a second quadrature are supplied with the checker. The same class representation at the principal double gives
\[
 .1078017447144012<\tau_{30}'(0)<.1078017447144013 .
\]
This interval also encloses the two-sided derivative $\Lambda'(0)$.

At the Epstein heat $h_0$, every unmarked zero is already real just below $h_0$ by the principal-class result \cite{q15}, and hence is simple at $h_0$ by the local heat expansion. Section~\ref{sec:uniform-tail} controls all high zeros uniformly also for negative $e$. Count-one discs consequently preserve all unmarked simple zeros for both signs of small $e$. The two ordinary reflected landings have the same time by spatial evenness. Thus $\Lambda(e)=\tau_{30}(e)$ on an open neighbourhood of zero. Both derivatives agree.

For the nonconvex horizontal section in Figure~\ref{fig:family}, take $e=2/3$, $t=9/40$ and $x=987/4$. A separate evaluation of the same two class kernels gives
\begin{equation}
 -2.03 < 10^{160}\bigl((H_e)_x^2-H_e(H_e)_{xx}\bigr)(t,x) < -2.02 .
 \label{eq:mid-witness}
\end{equation}
The evaluator enumerates the forms through level $256$ and integrates on $[0,4]$ with $64$-point Gauss--Legendre quadrature on each of $128$ equal panels. On a disc of radius $1/4$ about the panel centre, the truncated integrands through spatial order two have modulus less than $10^{40}$. The panel half-width is $1/64$, so Cauchy's estimate bounds the tail after degree $127$ by $10^{40}(1/16)^{128}(16/15)$. Both integration and the positive quadrature rule have norm equal to the panel length. The resulting total quadrature bound, together with the omitted lattice levels and the integral beyond $4$, is less than $10^{-110}$ for each of the three entries. The supplementary program encloses the evaluations in $512$-bit ball arithmetic. The strict sign in \eqref{eq:mid-witness} detects a nonreal zero independently of the location of the $247$ landing.

\section{Passing from finitely many zeros to the full flow}\label{sec:contraction}
The first interval of coefficients illustrates the upper bound behind Theorem~\ref{thm:main}. For $0\le e\le .01$, at $t_0=219/800$ all zeros except the marked quartet lie in $|\Im z|\le B=1/4$. Until $S=t_0+B^2/2=61/200$ the moving open discs $|z\mp \xi(t)|<\nu(t)$ about the two real centres contain no unmarked zero; the quartet is $\pm \xi(t)\pm i \nu(t)$. The certified isolating contours trace this quartet to its landing at $\tau_{30}(e)>S$. Here is why these facts imply that every competitor has landed by $S$, including zeros beyond the finite census.

Fix the coefficient. Form radial polynomial truncations $p_n$ of the entire function at $t_0$, taking full conjugation and reflection orbits and retaining the quartet. The product has genus zero in $z^2$. The zero-counting estimate of order less than two gives $|p_n(z)|\le C\exp(C|z|^p)$ for some $p<2$, with $C$ independent of $n$. For instance the logarithm of the majorant product is bounded by integrating $\log(1+r^2/u^2)$ against the counting function at $r=|z|$. Partial integration reduces its growth estimate to $O(r^p)\int_0^\infty v^{p-1}/(1+v^2)\,dv$ with $0<p<2$. Hence
\[
 \mathcal T_\tau p_n(z)=\pi^{-1/2}\!\int_{\mathbb R} e^{-v^2}p_n(z+2i\sqrt\tau v)\,dv
 \longrightarrow H_e(t_0+\tau,z)
\]
locally uniformly in $z$ and uniformly on bounded intervals of $\tau\ge0$. The marked-quartet comparison was proved for the principal Epstein endpoint in \cite[Theorem D.1]{q15}. The argument below follows the formulation in \cite[Theorem 8.4]{dh}.

The four true marked roots are simple and separated on the compact interval $[t_0,S]$. Choose a common radius $\rho>0$ such that the concentric circles of radii $\rho$ and $\rho/2$ about each marked path isolate that root. The union of the moving boundaries is compact in $(t,z)$, so $|H_e(t,z)|$ has a positive minimum there. Uniform convergence and Rouch\'e's theorem give the Hurwitz zero count simultaneously for every $t\in[t_0,S]$: each inner disc and its corresponding outer disc contain exactly one polynomial root, counted with multiplicity. In particular $\delta=\rho/2$ separates every unmarked polynomial root from every marked polynomial root, uniformly in time for large $n$. Write $\pm\xi_n(t)\pm i\nu_n(t)$ for the four marked polynomial roots. Then $\nu_n(t)\to \nu(t)$ uniformly. The positive minimum of $\nu$ on this same interval gives $\nu_n(t)>0$ throughout it.

For a simple upper root $z=x+iy$ of the polynomial flow, $z'=2\sum_{w\ne z}(z-w)^{-1}$. The vertical contribution from the pair $\xi_n\pm i \nu_n$ is
\[
 -4y\frac{(x-\xi_n)^2+y^2-\nu_n^2}
 {[(x-\xi_n)^2+(y-\nu_n)^2][(x-\xi_n)^2+(y+\nu_n)^2]} .
\]
For $y>0$ this contribution is nonpositive outside the open disc and vanishes on its boundary. Let $\eta_n$ be the maximum, over both centres, times and unmarked roots, of the positive part of $\nu_n^2-(x\mp \xi_n)^2-y^2$. It tends to zero. Otherwise a subsequence in a bounded neighbourhood of a marked disc would converge to a true unmarked root in its interior, contradicting the disc census and uniform separation.

Write $D_0=\max(B,\nu(t_0))$ and let $q_n$ be the maximum squared height of the unmarked roots (zero if they are all real). Ordinary strip contraction bounds all heights by $D_0$. For a highest upper unmarked root of height $y>0$, its own conjugate contributes $-1/y$ to its vertical velocity. The other unmarked roots contribute at most zero in total. Each of the two marked pairs contributes at most $4y\eta_n/\delta^4$. Multiplication by $2y$ gives
\[
 D^+q_n\le -2+
 \underbrace{(2y)\,2\,(4y)\eta_n/\delta^4}_{\le\,16D_0^2\eta_n/\delta^4}
 \qquad(q_n>0).
\]
At a multiple root, write the polynomial locally as $(z-w)^m g_0(z)$ with $g_0(w)\ne0$. The split roots are $w+\sqrt h\,\xi_j+2(g_0'/g_0)(w)h+O(h^{3/2})$; the $\xi_j$ are real Hermite roots. This follows from the heat expansion and the recurrence $h_{m+1}=Xh_m-2m h_{m-1}$ \cite[Lemma 8.2]{dh}. Thus only the external roots enter the first vertical displacement, and the same upper bound holds at a collision or a switch of the highest root.

The error $\epsilon_n=16D_0^2\eta_n/\delta^4$ tends to zero. The upper right derivative estimate gives $q_n(t)\le\max\{B^2-(2-\epsilon_n)(t-t_0),0\}$. In particular zero cannot start a positive excursion. Equivalently, with $\nu_n(t)>0$ throughout, the four marked roots already account for every nonreal root when $q_n=0$, and polynomial heat evolution cannot increase that count. At any fixed time a violation of the limiting strip by a true unmarked root would persist in a small zero-counting disc for all large $n$. This proves that all the true unmarked roots are real at $S$. Restart the polynomial approximation at $S$: each truncation then has at most four nonreal roots. Fixed-time disc counts pass this bound to the entire flow. The marked quartet accounts for all four on $[S,\tau_{30}(e))$. If there were a nonreal zero at $\tau_{30}(e)$, a small closed disc about it, disjoint from the real axis and with zero-free boundary, would retain a zero at times just below $\tau_{30}(e)$. The quartet cannot enter that disc so close to the landing, since $\nu(t)\to0$. Thus all zeros are real at the landing.

\section{The comparison down to heat one fifth}
\label{sec:warm-comparison}
The folds give lower bounds for $\Lambda$: immediately before an ordinary landing its two roots are nonreal. The upper bounds come from a census of all other roots. The following comparisons specify the parameter joins and the strict margins that establish the two maxima and the first switch.

\paragraph{The first maximum.}
The principal endpoint and its continuation to $e=.01$ are obtained at full height in the principal-endpoint certificate. The same fold continues from $.01$ to $.15$ in 142 closed parameter cells and from $.15$ to $.20$ in 50 further cells. At heat $219/800$ all unmarked zeros have imaginary part at most $1/4$ in absolute value. The marked roots lie in a pair of isolating discs about $\pm30.5$; inner radius $1/2$ and outer radius $3/4$ give the circle condition $\sqrt{2}/2<3/4$. The marked-quartet comparison of Section~\ref{sec:contraction} clears the unmarked roots by
\[
 219/800+(1/4)^2/2=.305.
\]
This precedes the marked landing on these intervals. At the peak the stationary equations reduce to $F=K=0$ and $e=-F_x/K_x$. Their directed faces are
\begin{align*}
 .1439717106145011695736870896340838&<p_1<.1439717106145011695736870896340841,\\
 .3132471102155522036098886848043905&<M<.3132471102155522036098886848043908.
\end{align*}
For the entire remaining segment $[.20,1]$, the same anchor heat has ordinary strip half-width $.28$. The resulting ceiling $219/800+(.28)^2/2=.31295<M$ proves that the peak is the unique full-family maximum. A finite contour bridges the low rectangle to the analytic tail. For $.20\le e\le.30$ the tail estimate at half-width $.28$ applies from $\mathcal N_{15}=30000$. For $.30\le e\le1$ an integer calculation at $8{,}307{,}200$ nodes on the critical edge leaves a uniform margin greater than $.02572797$ after interpolation and tail charges. Here $\mathcal N_{15}=|\Re z|\sqrt{15}/(4\pi)$.

\paragraph{Descent and the first switch.}
For $.20\le e\le.35$ the anchor $219/800$ now uses unmarked half-width $1/5$. Nine disjoint real sign changes account for the nine unmarked roots of the eleven-root low rectangle. A finite bridge reaches the analytic bound starting at $\mathcal N_{15}=30000$, where $x=4\pi \mathcal N_{15}/\sqrt{15}$. The unmarked clearing time is $.29375$ and $\tau_{30}(.35)>.29383$. The fold is decreasing throughout this interval.

The comparison permits several protected pairs to land at different
times. For each pair take a real-centred outer disc of radius $\rho_{\rm out}$,
together with its reflection. The outer discs are disjoint and have
zero-free boundaries and count two throughout the comparison. On an
initial time interval impose count two in a concentric inner disc of
radius $\rho_{\rm in}<\rho_{\rm out}/\sqrt2$, again with zero-free boundary. On any remaining
interval require two distinct real roots in the outer disc. If the
unmarked roots start in $|\Im z|\le B$ at $t_0$, their squared heights
are at most $\max\{B^2-2(t-t_0),0\}$.

Indeed, for a protected conjugate pair $\xi\pm i\nu$ in the inner disc
centred at $d$, one has $|\xi-d|+\nu\le\sqrt2\,|\xi+i\nu-d|<\rho_{\rm out}$. Its moving
disc $|z-\xi|<\nu$ lies in the outer disc, so the vertical force on a
highest unmarked root is nonpositive. Each protected real root
also contributes a nonpositive force. For the polynomial approximants
of Section~\ref{sec:contraction}, uniform Rouch\'e counts preserve the
inner and outer discs. On a closed interval of distinct real roots,
disjoint real-centred count-one discs keep both approximating roots
real. The squared-height derivative bound of that section now applies
to the sum over all groups, including at a collision. Passage to a
fixed-time zero-counting disc gives the stated bound for the entire
flow.

On $[.35,.575]$ the protected groups are centred at $30.08$ and $247$, and at $95.125$ on $[.35,.39]$, together with their reflections. The inner and outer radii are $(.64,.93)$ for the first centre and $(.49,.83)$ for the other two. The disc counts and the intervals on which the roots are already real are given in the supplement. At heat $1/5$ the unmarked half-width is $13/64$. The low rectangle extends to $x=40.75$. The bridge starts at $1629\pi/128$ and reaches $4000000\pi/128$, beyond $\mathcal N_{15}=30000$. The middle rectangle covers $30000\le \mathcal N_{15}\le600000$ and overlaps the infinite ray. The minimum normalised real part on its lower edge exceeds $.27217$. The $95$ landing precedes $\tau_{30}$ by more than $.06423813$ on $[.35,.39]$ and its window has already cleared the anchor strip for $.39\le e\le.575$. All remaining unmarked roots clear by
\[
 1/5+(13/64)^2/2=9037/40960=.2206298828125<h_c.
\]
On $[.35,.54]$ one has $\tau_{30}-\tau_{247}>.00697950$. On $[.54,.575]$ the derivative enclosures are $\tau'_{30}<-.45$ and $\tau'_{247}>.07$. The opposite order at the two faces and a simultaneous isolation of the two doubles give
\begin{align*}
 .55180848615294857160868492650704&<c<.55180848615294857160868492650707,\\
 .22415472248902253688504314813676&<h_c<.22415472248902253688504314813679 .
\end{align*}
The two double zeros have positive abscissae $30.0126445561\ldots$ and $246.9084193738\ldots$. There are also their reflections. Every other zero is simple there: the strict margin makes those zeros real before the crossing, and a real multiple would split into nonreal zeros upon a sufficiently small cooling. The left and right slopes are $-.5219129281\ldots$ and $+.0918799974\ldots$.

\paragraph{The second maximum.}
On $[.575,.75]$ the same $1/5$ anchor and $13/64$ half-width suffice with the $247$ pair alone protected. Here the finite lower edge reaches $\mathcal N_{15}=1250000$ and the analytic ray starts at $\mathcal N_{15}=1200000$. The clearing time $.2206298828125$ is below the $247$ landing all the way to its descending crossing of that time at $.7658572578\ldots$. The stationary point of this branch has
\[
 p_2=.652330396200137479\ldots,\qquad
 h_p=.229026298366074877\ldots .
\]
Lemma~\ref{lem:fold} gives uniqueness on the joined branch. For $.75\le e\le1$, an argument-principle count at $1/5$ exhausts the unmarked roots with real sign changes. In both finite ranges beyond the low rectangle, sign changes account for the entire unmarked count (Appendix~\ref{app:census}). The large-height argument continues this count to infinity. Thus the marked pair still gives the threshold through its crossing of $1/5$ at $e_{.20}=.8451438673926714564\ldots$, and $\Lambda(e)\le1/5<h_p$ for every $e\ge e_{.20}$. This proves uniqueness of the second peak on $[c,1]$.

\section{Counting every zero on the descending branch}
\label{sec:global-cold}

Let $e_t$ denote the solution of $\tau_{247}(e)=t$ on the descending
part of the branch and put $\mathcal A(t)=\{e\in[0,1]:\Lambda(e)\leq t\}$.
The all-height calculation gives
\[
 \Lambda(e)=\tau_{247}(e)\quad(c\leq e\leq e_{.122}),\qquad
 \mathcal A(t)=[e_t,1]\quad(.122\leq t\leq .20),
\]
where
\[
 .9518160189785943508728273820349\leq e_{.122}
 \leq .9518160189785943508728273820587.
\]
At heat $.122$ the only multiple zeros at the left endpoint are the
247 double zero and its reflection. At every larger coefficient through $1$
all zeros at this heat are simple.

\paragraph{What must be counted.}
A local collision supplies a lower bound for $\Lambda(e)$ because the
pair is nonreal immediately below its landing heat. Equality requires
control of every other zero at that heat. The count starts at an already
all-real warm face and continues along the actual fold. Three overlapping
regions serve different purposes. The inner cylinder classifies the marked
collision and excludes other real multiple zeros. In the middle, moving
real walls enclose a known number of zeros. At larger heights a phase
estimate gives simplicity. A separate complex exterior, uniform in the
parameters, prevents a first nonreal pair from entering from infinity.

Write $s=1/2+ix/2$, $\gamma(s)=s(s-1)(2\pi/\sqrt{15})^{-s}\Gamma(s)$,
$\alpha=\gamma'/\gamma$, and $M_0=\gamma\exp(t\alpha^2/4)$, evaluated at
$s$. A bare wall of index $j$ solves $\arg M_0=j\pi$. Let $I=I_{\pi/2}$ be the one-sided trace obtained with the auxiliary
kernel $\exp(w^2-i\pi w/2)$ in the cold certificate. Its contour split
gives $H=2\Re I$ for real $x$. At a bare wall the sign is fixed by
\[
 (-1)^j H/(2|M_0|)=\Re(I/M_0)>0.
\]
The phase and the positive normalisation are independent of $e$, so
it suffices to prove this inequality on the two coefficient faces.
For the last two heat slabs the following lower bounds include the
finite-sum, interpolation, saddle and omitted-tail errors. There are
$1{,}203$ base panels on each coefficient face.
\[
\begin{array}{c|cc}
 \text{heat slab}&e=.9488&e=1\\ \hline
 {[.124,.126]}&.043975249913&.006173083782\\
 {[.122,.124]}&.012795991768&.018978380130
\end{array}
\]
On $[.122,.124]$ at $e=593/625$, the signed sum through $160$ million left $595$ panels without a positive bound, with worst lower bound $-.027043386903$. Including the signed terms through $224$ million gives the positive floor $.012795991768$ on all $1{,}203$ panels.
Separate interval contractions enclose the descending fold on both
slabs and place it between these coefficient faces. In the last slab
a further $136$ panels per face extend the signed enclosure beyond
the new upper bare wall, with respective floors $.055951106462$ and
$.025693289383$.

In the exterior, write $\theta$ for the adjusted arithmetic phase and $Y$
for the corresponding real normalised trace. The certificate gives
$\theta_x>0$ and
\[
 P=Y\cos\theta-\frac{Y_x}{\theta_x}\sin\theta>0.
\]
A real multiple zero would give $P=0$. Moreover,
$(Y/\sin\theta)'=-\theta_x P/\sin^2\theta$ between adjacent adjusted
walls. The signs at the two walls alternate, so each complete gap contains
exactly one simple zero.

\paragraph{The join at heat $.124$.}
The upper wall at $.126$ also applies at $.124$. The next heat slab needs an upper wall farther out, at physical ordinate $256{,}978{,}517\pm1$. Appendix~\ref{app:census} records the old and new indices and the gap count. At the joining heat the preceding
exterior proves one simple zero per adjusted gap in the added region.
The adjusted and bare arguments differ by less than $.903$ radians.
A bare wall and its corresponding adjusted wall have the same sign,
and the segment between them lies in at most one adjacent adjusted gap.
Its only possible zero would be simple and would change that sign.
Moving from the adjusted to the bare walls therefore preserves occupancy.
The inner bare wall stays in $2{,}410{,}000\pm1$ inside the classified
cylinder. The real simplicity estimate begins at $256{,}977{,}517$
and thus overlaps the upper bare wall. On $[.122,.123]$ the complex
exterior begins farther out, at $256{,}978{,}639$, and joins the hotter
exterior. It confines every possible first loss of reality to a compact
region. At such a first loss a pair must meet at a real multiple zero:
each simple real zero persists in a conjugation-invariant count-one
disc. The real simplicity estimate covers the interval between the
upper bare wall and the complex exterior.

Up to a first competing contact, the nonzero bare walls preserve the
entering count with multiplicity in the middle interval. At the contact
the alternating signs give at least one distinct real zero in each of
its gaps. The entering count equals this same number,
so every gap contains exactly one simple zero. The inner classification
and the real exterior exclude a competitor on either side.
The marked fold supplies the matching lower bound for the threshold.
At fixed heat, increasing $e$ from $e_t$ opens this pair to the real
side. The same wall signs hold up to $e=1$, with an independent inner
cylinder check for high coefficients. The classified lower folds exclude
$e<e_t$. This establishes the horizontal sections and completes the proof of Theorem~\ref{thm:main}.

\section{The next crossing and its spatial scope}
\label{sec:cold-cylinder}

Write $\Lambda_X(e)$ for the least heat above which all zeros with
$|\Re z|\leq X$ stay real. For $X=2{,}600{,}000+3/16$ the calculation
gives
\[
 \Lambda_X(e)=
 \begin{cases}
  \tau_{247}(e),& c\leq e\leq b,\\
  \tau_{23739}(e),& b<e\leq e_{\rm cyl},
 \end{cases}
 \qquad \tau_{23739}(e_{\rm cyl})=.06304,
\]
where $e_{\rm cyl}=.98181812673889160\ldots$ is the unique isolated endpoint specified in the supplement. At the switch,
\[
 b=.98181260164284901029\ldots,\qquad
 t_b=.06304667904094591125\ldots .
\]
The two positive double zeros lie near $246.45590031$ and $23739.29790297$. Their landing slopes at $b$ are $-2.9203138769\ldots$ and $-1.2086776850\ldots$, respectively. Both times decrease. The higher pair takes over because its time decreases more slowly. The $5{,}211{,}440$ other positive zeros in the cylinder are simple.

The local crossing can be reproduced separately. Set $G=e^{.783x}H_e(t,x)$ and solve the four equations $G=G_x=0$ at both positions with common $(e,t)$. The local checker evaluates both theta kernels at $196{,}609$ shifted nodes with 288-bit ball arithmetic. On a four-dimensional cube of radius $10^{-45}$, the interval Jacobian $J$ of this system and a dyadic preconditioner $B$ satisfy $\|I-BJ\|_\infty<7.54\cdot10^{-43}$. The image lies inside the cube, and the refined rational intervals for $b$ and $t_b$ each have width below $10^{-55}$. The isolating cube lies in the previously continued branch boxes. These checks identify the two folds and the change in their ordering.

A fixed-cylinder assertion requires a calculation on the vertical sides
because a nonreal zero can enter across a side without colliding on the
real axis inside. On the enlarged positive side the normalised modulus
of $H$ is at least $3.522383$ throughout the required strip and parameter
range. At the all-real entry heat $.1385$ the old and new sides have bare
phase indices $4{,}823{,}019$ and $5{,}211{,}444$. Both terminal partial
gaps are empty, giving $388{,}425$ additional positive zeros. Across the
added annulus a sign enclosure for at least one of
$G=\exp((\pi/4-1/88000)x)H$ and $G_x/8$ excludes a real multiple.
The side bound preserves the annular count. The same tests cover a
two-parameter rectangle containing the crossing, in which only the two
ordinary marked folds can change the number of nonreal zeros.

For $e_{.122}<e\le e_{\rm cyl}$, fix $e$ and start at the marked landing given by the formula for $\Lambda_X(e)$. The census gives reality in the
cylinder at that heat. Up to heat $.14$ the two vertical sides are
zero-free on $|\Im z|\le1.5$, uniformly for $.937\le e\le1$, and the
global zero strip lies strictly between the two horizontal sides. In this bounded rectangle simple real
zeros persist. At a real multiple, the local Hermite expansion of
Section~\ref{sec:contraction} has distinct real leading roots on the
hotter side. Disjoint count-one discs about those roots, in the scaled
coordinate, give real roots by conjugation. These two facts preclude a
first nonreal pair before $.14$. At $.14$ the global horizontal section
contains all the coefficients under consideration, and heat persistence
then applies at every hotter time. Arbitrarily small cooling at the
later ordinary landing produces a nonreal pair inside the cylinder.
This proves both inequalities required for $\Lambda_X(e)$. On the
earlier all-height segment the same lower bound follows from the
ordinary landing and the upper bound from Theorem~\ref{thm:main}.

Let $E_2$ be the right endpoint of the interval of all-height agreement
with $\tau_{247}$ starting at $c$. The global conclusions are
\[
 e_{.122}<E_2\leq b,\qquad t_b\leq\Lambda(b)<.122 .
\]
The strict lower bound for $E_2$ uses simplicity off the marked pair
at $e_{.122}$ and an exterior bound valid in a neighbourhood. An earlier
loss requires an additional real multiple at $t=\tau_{247}(e)$,
$e_{.122}<e<b$, with $|x|>2{,}600{,}000.54244344$. The upper cutoff
depends on the heat slab. An additional positive multiple at the tie
itself would have to satisfy
\[
 2{,}600{,}000.54244344<x<435{,}819{,}440{,}590{,}902.
\]
A certified nonreal zero at heat $\tau_{247}(e)$ for a single $e_{.122}<e<b$ would give $\Lambda(e)>\tau_{247}(e)$ there. An additional real double at the predicted heat requires a comparison of landing times on either side to decide whether it overtakes the marked branch. Even if agreement reaches $b$, identifying $23739$ as the sole successor requires excluding a third tie at greater height. The supplement gives separate real-contact and complex-witness cutoffs for thirteen heat slabs.

\section{What happens at full restoration}
\label{sec:euler-end}
\begin{theorem}[Continuity and positive thresholds]\label{thm:endpoint}
For every $0\le e<1$, the unheated function $Q_e$ has zeros with
$\Re s>1$. Such zeros occur arbitrarily high and escape every bounded
ordinate interval as $e\uparrow1$. The threshold $\Lambda$ is continuous
on $[0,1]$ and strictly positive on $[0,1)$. Whenever $\Lambda(e)>0$,
the function $H_e(\Lambda(e),\cdot)$ has a multiple zero at some $x>0$ and another at $-x$. At the Euler endpoint,
\begin{equation}
 \Lambda(1)=0\quad\Longleftrightarrow\quad
 \text{all nontrivial zeros of $\zeta$ and $L(s,\chi_{-15})$ have real part $1/2$.}
 \label{eq:euler-end}
\end{equation}
\end{theorem}

\begin{proof}
For each $e<1$, the supporting-line argument of Appendix~\ref{sec:bare-asymptotic}
gives $\beta(e)>1$ and zeros arbitrarily close to this abscissa at arbitrarily
large ordinates. At $e=0$ their existence is the classical result of Davenport
and Heilbronn \cite{dh1936}. For $0\le e<1$ it also follows from the
two-monomial case of Booker and Thorne's Theorem~1.2
\cite{bookerthorne,bookercorrection}, applied to $\zeta$ and the three
distinct primitive Dirichlet $L$-functions in $A$ and $D$. A small disc about any one of
these zeros, in the physical coordinate and disjoint from the real axis,
retains its count for small positive heat. Hence $\Lambda(e)>0$ for
$e<1$. For a quantitative bound on the de Bruijn--Newman constant of the Riemann kernel forced by a hypothetical off-line zeta zero, see Cáceres, Part~35 \cite{caceres35}. Absolute convergence and the common leading Dirichlet coefficient
give a uniform zero-free right half-plane. On compact subsets of the
remaining strip $\Re s\ge1$, $(s-1)Q_e$ converges uniformly to
$(s-1)\zeta(s)L(s,\chi_{-15})$, which is nowhere zero there. This
proves escape in ordinate.

At $e=1$ the nontrivial zeros of the two factors give precisely the zeros
of the unheated completion, with multiplicities. Dobner's theorem for
the extended Selberg class \cite{dobner} gives $\Lambda(1)\ge0$ in the
present normalisation. Reality at the threshold follows by local
uniform convergence. These observations give \eqref{eq:euler-end}.

For continuity, fix $e_0$. At any heat below $\Lambda(e_0)$, a nonreal
zero persists for nearby coefficients by the same disc argument. For
the opposite inequality take $\Lambda(e_0)<t<0.32$. This is possible
by the full-family maximum, and $t>0$ by the preceding bounds. All
zeros at this heat are real and simple. A real multiple would have
nonreal roots at a slightly earlier heat still above $\Lambda(e_0)$,
by the local Hermite expansion. Section~\ref{sec:uniform-tail} makes the
large-ordinate simplicity and reality uniform in $e$. On the compact
remainder each real zero persists in a conjugation-invariant disc of
count one, and the compact complement stays zero-free. Thus
$\Lambda(e)\le t$ for $e$ near $e_0$. Letting $t$ decrease to
$\Lambda(e_0)$ gives upper semicontinuity.

Finally, let $t_*=\Lambda(e)>0$. All zeros at $t_*$ are real. If all
were simple, the uniform tail on a compact heat interval in $(0,1)$
containing $t_*$ in its interior, together with the count-one discs on
the compact remainder, would keep every zero real at some heat below
$t_*$. This contradicts the definition of $\Lambda(e)$. Positivity at $x=0$
from Section~\ref{sec:witness} and evenness give the asserted pair at $\pm x$, $x>0$.
\end{proof}

The endpoint has a separate law at heat zero. If
$\beta(e)=\sup\{\Re s:Q_e(s)=0\}$ and $\varphi=(1+\sqrt5)/2$,
Appendix~\ref{sec:bare-asymptotic} gives
\[
 \beta(e)-1\ \sim\ \frac{3}{\log\varphi}\,\frac{1-e}{1+e}
 \qquad(e\uparrow1).
\]
In particular $\beta(e)$ approaches $1$ from above.

\begin{remark}[The fully restored endpoint]
If every nontrivial zero of $\zeta$ and $L(s,\chi_{-15})$ has real part $1/2$, then \eqref{eq:euler-end}, continuity and the certified interior maximum give
\[
 \lim_{e\uparrow1}\Lambda(e)=\Lambda(1)=0,\qquad
 \Lambda([0,1])=[0,M],\qquad \Lambda([0,1))=(0,M].
\]
Thus $e=1$ is the unique minimiser. At heat zero the same hypothesis and
the factorisation $Q_1=\zeta L(\cdot,\chi_{-15})$ give
$\beta(1)=1/2$. The trivial zeros lie to the left and $\zeta$ has
nontrivial zeros. The jump from the left limit $1$ to $1/2$ concerns
unheated zeros whose ordinates escape to infinity.

Under the same critical-line hypothesis there is a restriction on the locations of last collisions. Let
$e_n\uparrow1$ and choose a multiple zero $x_n$ at heat
$t_n=\Lambda(e_n)$. If a subsequence tends to a finite $x_*$, then
$H_1(0,x_*)=(H_1)_x(0,x_*)=0$. Indeed $t_n\to0$ and the theta integral
and its first spatial derivative converge locally uniformly. Under the
endpoint factorisation, such a limit is therefore a multiple zero of
one completed factor or a zero shared by both.
\end{remark}

\section{Landings below the threshold and the other Euler endpoint}\label{sec:additional-hills}
\label{sec:extra-landings}
The positive DH weight has a landing near negative ordinate $-11827$
which becomes globally last at the first switch. Its maximum occurs
earlier. Continuation on $[.30,.46]$ and isolation of the common
zero of the two heated components give
\[
 \begin{aligned}
 .3619256612169 &<v< .3619256612172,\\
 .2141534643383 &<t< .2141534643386 .
 \end{aligned}
\]
The absolute abscissa is $11826.88660700283\ldots$ and the
second derivative of the landing time belongs to $(-.532214,-.532211)$.
The fold is ordinary throughout this interval. Every stationary
point of a nonconstant ordinary branch is a strict maximum by Lemma~\ref{lem:fold}, so the displayed maximum is unique there. The branch at
positive ordinate near $481$ stays above $.222$ on $[.35,.40]$,
by the comparison at the first switch. Thus another pair is still
nonreal immediately above this secondary maximum.

For discriminant $-15$, the branch $\tau_{30}$ extends as an ordinary
landing from $e=.01$ to $e=-.89$, with $\tau_{30}'>.0928$ on this whole
interval. It meets heat zero at
\[
 -.88377107656092548083<e<-.88377107656092548080 ,
 \quad x=31.6870172806180\ldots .
\]
This zero-heat event also lies strictly below the full threshold.
Indeed the prime-phase body of Appendix~\ref{sec:bare-asymptotic}
is invariant under reflection about the imaginary axis. This
reflection exchanges the logarithmic targets for $e$ and $-e$,
so that $\beta(-e)=\beta(e)>1$ for $-1<e<1$.
An off-line zero at heat zero persists at small positive heat.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{extra_landings.pdf}
\caption{Left, the first discriminant $-15$ landing continued through
the Epstein midpoint to heat zero. Right, the DH landing near $-11827$
and the branch at positive ordinate near $481$.
Circles mark the zero-heat event and the secondary maximum.
The filled point marks the switch to the remote pair.
Lines interpolate between enclosed branch values.}
\label{fig:extra-landings}
\end{figure}

The supplementary verifiers use $450$ closed parameter cells on the
negative extension of $\tau_{30}$ and $160$ on the remote DH branch.
The largest contraction factors are respectively below $.156$ and
$.037$. Pointwise event isolation uses $(H,H_x)=0$ in $(x,e)$ at
fixed heat zero in the first case, and the two scaled component values
in $(x,t)$ in the second. Each isolated solution lies in a certified
continuation cell.

\subsection{A central landing at the other Euler product}
The full Euler-to-Euler interval has a larger maximum than the
restoration half $[0,1]$. At $e=-1$ the bare product $D$ is regular
at $s=1$; in the common completion the factors $s(s-1)$
supply zeros at $z=\pm i$. At positive heat an ordinary double at
the origin has landing time
\[
 .46852083510244661571<t_{\mathrm{axis}}<.46852083510244661574 .
\]
Indeed $H_{-1}(.468,0)<0<H_{-1}(.469,0)$, and direct
interval evaluation of the theta integral gives
$.091<\partial_t H_{-1}(t,0)<.092$ throughout that time interval.
Bisection gives the displayed enclosure. Evenness and
$H_{xx}=-H_t\ne0$ at the central zero show that this is an ordinary
double, with a nonreal pair just below. Conversely, at heat zero the
Euler product, functional equation and common completion put every
zero in $|\Im z|\le1$. De Bruijn's strip contraction gives the bounds
\[
 .46852083510244661571<t_{\mathrm{axis}}\le\Lambda(-1)\le\tfrac12 .
\]
The upper bound is strict. At heat $1/2-\delta$, the strip theorem
places every zero in $|\Im z|\le\sqrt{2\delta}$. At heat $1/2$ the
zeros are all real. A zero of multiplicity at least three there would
split on cooling with an extreme imaginary Hermite coefficient larger
than $\sqrt 2$, contradicting this strip. Indeed the sum of the squared real Hermite roots of degree $m$ in this normalisation is $2m(m-1)$. For $m=3$ one root is zero, and for $m>3$ the mean square already exceeds two. At a putative double $r$,
write $H_{-1}(1/2,r+w)=w^2 f(w)$ and $a=f'(0)/f(0)$. Expansion by
the backwards heat operator gives
\[
 w_\pm=\pm i\sqrt{2\delta}-2a\delta
       \mp i\sqrt{2}\,(\log f)''(0)\delta^{3/2}+O(\delta^2).
\]
Indeed the first three monomials $w^2, w^3, w^4$ evolve on cooling
to $w^2+2\delta$, $w^3+6\delta w$, and
$w^4+12\delta w^2+12\delta^2$, respectively. The real order-one
canonical product gives $(\log f)''(0)=-\sum_{r_j\ne r}(r-r_j)^{-2}<0$,
counting multiplicities; the positive-heat asymptotic gives infinitely
many other real zeros. Hence these two roots also exceed the allowed
strip width. Thus all zeros are simple at $1/2$, and the uniform
positive-heat tail and compact stability give $\Lambda(-1)<1/2$.

On the full segment the common unheated strip gives a uniform finite heat ceiling. The positive-heat simple-real tail of Section~\ref{sec:uniform-tail} and compact zero discs, as in the endpoint continuity proof, give continuity of $\max\{.4,\Lambda(e)\}$ on $[-1,1]$. Its maximum exceeds $.468$ and hence is attained by $\Lambda$. Consequently every maximiser on the full Euler-to-Euler interval
lies in $[-1,0)$, although the two identified peaks of the restoration
curve belong to $(0,1)$. The estimate leaves open which pair is
globally last at $e=-1$.

There is an exact real-axis test for equality of $t_{\mathrm{axis}}$ with the maximum on $[-1,1]$. Here $F$ and $K$ denote the heated completions. Put $g(x)=-F(t_{\mathrm{axis}},x)/K(t_{\mathrm{axis}},x)$, cancelling common zeros in the local quotients. Then
\[
 \sup_{-1\le e\le1}\Lambda(e)=t_{\mathrm{axis}}
 \quad\Longleftrightarrow\quad
 \nexists\,x>0:\ g'(x)=0,\quad -1<g(x)<1 .
\]
Here the value $g(x)$ must be finite. Indeed $H_1$ has only simple real zeros at this heat, and its common factors with the pencil are real and simple. Away from these fixed zeros, or after local cancellation at one of them, the moving real roots are the solutions of $g(x)=e$. An interior critical value makes some of the moving roots nonreal on at least one side. Conversely, any first loss of reality from $e=1$ would require such a value. In this argument $x=0$ occurs only at $e=-1$, because $H_e(t_{\mathrm{axis}},0)=(1+e)K(t_{\mathrm{axis}},0)$ and $K(t_{\mathrm{axis}},0)>0$ by the nonprincipal class kernel in Section~\ref{sec:witness}. The uniform positive-heat tail extends to this full segment: the common leading Dirichlet coefficient is one and the other coefficients are bounded in absolute value by the divisor function, since $Q_e$ is a convex combination of the two Euler products. Thus the argument of Section~\ref{sec:uniform-tail} applies unchanged. In particular the real critical points of relevant value lie in a compact interval. The compact simple roots persist by isolating discs, and the endpoints follow by local uniform convergence. The central landing gives the reverse lower bound. Evaluating the finite test on the enlarged segment remains open.

\begin{remark}
If all nontrivial zeros of $L(s,\chi_{-3})$ and $L(s,\chi_5)$ lie on the
critical line, then $\Lambda(-1)=t_{\mathrm{axis}}$. Under this hypothesis
the only nonreal pair at heat zero is $z=\pm i$. Truncate the even product
at heat zero, retaining this factor and successively adjoining real
reflected factors. Each polynomial starts with exactly one nonreal pair.
Forward heat evolution only removes such pairs by the local Hermite
expansion. The polynomial heat flows converge on compact sets by the
dominated Gaussian integral of Section~\ref{sec:contraction}, so the full
flow has at most one pair at every positive heat. Immediately below
$t_{\mathrm{axis}}$ that pair belongs to the central double. Any nonreal
zero at $t_{\mathrm{axis}}$ would persist in a disjoint disc, a contradiction.
\end{remark}

\section{Unconditional reality of the pure heated endpoints}\label{sec:pure}
\begin{corollary}[Pure Euler endpoints at positive heat]\label{cor:pure}
In the wide coordinate $s=(1+iz)/2$, both pure quartic-character completions
modulo five have only real zeros at every $t\ge t_{\rm rat}=487993/2000000=0.2439965$.
The heated completion of $\zeta_{\mathbb K}$ has only real zeros at every
$t\ge0.122$. All zeros are simple at the two stated initial heats.
\end{corollary}
\begin{proof}
At $e=1$ the last assertion for $\zeta_{\mathbb K}$ follows from the strict
upper-coefficient comparison at heat $.122$ in Section~\ref{sec:global-cold}.
For the character endpoints $t_{\rm rat}<h$. A separate calculation at this
rational heat is therefore needed.

Let $Z=999997.375$. The heat- and weight-uniform wall in
Proposition~\ref{prop:regional} keeps the number of zeros inside $|\Re z|\le Z$
constant from $(\mu,t)=(0,h)$ to $(\pm1,t_{\rm rat})$. At the reference
point every zero is real and simple. On $0\le x\le Z$ enclose the value
and derivative of the even component by interpolation on 89 consecutive
validated nodes. Each cluster of cells admitting zero has derivative of one
strict sign and opposite signs at its two ends. Doubling the positive
count gives the total multiplicity. At the target heat, real sign changes
for $E+O$ and $E-O$ on the positive axis, together with reflection, exhaust
that same total. The values at zero, at the gauge change $x=197060$ and at
the walls are strictly nonzero. Appendix~\ref{app:end-count} gives the
integers and the evaluation error. It follows that every zero in the
rectangle is real and simple.

Outside the cylinder repeat the finite-band calculation of
Section~\ref{sec:dh-global} at $t_{\rm rat}$ with its own phase and
amplitudes. The first and last faces use the whole-segment peak indices of Appendix~\ref{app:census}.
The former lies strictly inside the cylinder. The boundary winding gives
one zero per gap on average. The binary64 Fourier enclosure, with the
deductions given in that section, has minimum signed clearance above
$.02203$ on the whole band for the entire coefficient rectangle. The
alternating signs provide one distinct real zero in every open gap,
exhausting the winding count. The last face is beyond
$\mathcal N_5=6350$. The joint phase and infinite comparisons used there
are uniform for $.24399\le t\le .24400$, which includes $t_{\rm rat}$.
This proves simplicity and reality at all remaining ordinates. De Bruijn's
real-zero preservation gives both assertions at later heats.
\end{proof}

\section{A uniform tail at positive heat}
\label{sec:uniform-tail}
Ki, Kim and Lee prove that at fixed positive heat all but finitely many zeros of the Riemann transform are real and simple, and extend their argument to a class of Dirichlet series with theta reciprocity \cite[Theorem~1.3 and Sect.~6]{kkl}. For fixed $e$, the present kernel fits their setting with frequencies $c_0 n$, first Dirichlet coefficient $1$ and Mellin multiplier $s(s-1)$. The following estimate gives one height cutoff for the whole coefficient interval and each compact heat interval specified below.

Fix $0<t_-\le t\le t_+<\infty$. All zeros above a sufficiently large physical ordinate in absolute value are simple and real, uniformly in $t$ and $e\in[-1,1]$. Indeed the two Euler products have leading coefficient one and Dirichlet coefficients bounded by the divisor function, hence so does every convex mixture. For $\Re s\ge3$ the absolute tail is at most $\zeta(3)^2-1<1$. The factor $s(s-1)$ at $e=-1$ introduces only the two fixed unheated locations $0,1$ in the $s$-plane. The assertion supplies the compactness used in the fold and endpoint arguments. Its qualitative form suffices here.

Put $s_0=1/2+iT$, $c_0=2\pi/\sqrt{15}$, $\gamma(s)=s(s-1)c_0^{-s}\Gamma(s)$, $G_e(s)=\gamma(s)Q_e(s)$, and $\ell_{15}=\log(T/c_0)$. The Gaussian representation of the positive-time solution in the $s$ coordinate, from $s=(1+ix)/2$, is
\[
 (\pi t)^{-1/2}\int_{\mathbb R} e^{-(u-\delta)^2/t}G_e(s_0+u)\,du
 =V(\delta)+\overline{V(-\bar\delta)} .
\]
Here $V$ is the integral over $u\ge0$ with the same normalisation. The splitting uses the functional equation. Let $\alpha=\gamma'(s_0)/\gamma(s_0)=\ell_{15}+i\pi/2+O(T^{-1})$. Uniformly for $\delta$ in each fixed compact rectangle,
\[
 V(\delta)=\gamma(s_0)\exp(\alpha\delta+t\alpha^2/4)(1+o(1)).
\]
Indeed Stirling's formula gives $\gamma(s_0+u)/\gamma(s_0)=e^{\alpha u}(1+O(\ell_{15}^4/T))$ for $0\le u\le \ell_{15}^2$. Completing the square gives
\[
 \left|\frac{\exp(-(u-\delta)^2/t+\alpha u)}
                {\exp(\alpha\delta+t\alpha^2/4)}\right|
 =\exp\!\left(\frac{(\Im\delta+t\Im\alpha/2)^2}{t}\right)
  \exp\!\left(-\frac{(u-\Re\delta-t\Re\alpha/2)^2}{t}\right).
\]
The first factor is bounded uniformly on the stated rectangle and heat interval. The segment $0\le u\le1$ contributes $o(1)$ even after the uniform polynomial bound $|Q_e|=O((1+T)^2)$ obtained by partial summation. On $1\le u\le t_-\ell_{15}/4$ the Gaussian is exponentially small in $\ell_{15}^2$ and $|Q_e|\le\zeta(3/2)^2$. On $u\ge t_-\ell_{15}/4$ the majorant $\zeta(1/2+t_-\ell_{15}/4)^2-1$ for $|Q_e-1|$ tends to zero. The far tail $u\ge \ell_{15}^2$ is negligible for the exact integrand, since the gamma recurrence and a beta-integral bound give $|\Gamma(s_0+u)/\Gamma(s_0)|\le 2(T+u+2)^{u+1}$, while $\log(T+u+2)=o(u)$ there. The model extended over the whole real line integrates exactly.

Write $B=\gamma(s_0)\exp(t\alpha^2/4)$, $m=\operatorname{Re}\alpha$. The model for the full integral is $B e^{\alpha\delta}+\bar B e^{-\bar\alpha\delta}$, with error $o(1)$ times the sum of the two moduli. For $|\operatorname{Re}\delta|\ge1/m$ the modulus of the model divided by that sum is at least $\tanh 1$. For $\arg B+m\operatorname{Im}\delta\in\pi\mathbb Z$ the ratio is one. In the central strip bounded by $\operatorname{Re}\delta=\pm1/m$, two consecutive horizontal lines of the latter kind enclose one simple model zero. Rouch\'e's theorem preserves that count; reflection in the critical line puts the true zero on the line. The coefficient-uniform zero-free half-plane of the bare Dirichlet series and de Bruijn contraction place all zeros in a common vertical strip. Choose the fixed $\delta$ rectangle wide enough for that strip and with $|\operatorname{Im}\delta|\le1$. For every sufficiently high $T$, the two consecutive horizontal lines on either side of zero lie in this rectangle. This proves the assertion at every large ordinate.

\subsection{Uniformity for the Davenport--Heilbronn segment}\label{sec:dh-tail}
For the segment in Theorem~\ref{thm:dh}, fix a compact heat interval $[t_-,t_+]\subset(0,\infty)$. The same argument gives a height beyond which all zeros are simple and real, uniformly in $|\mu|\le1$. Here are the changes in the estimates, including the dependence on the phase of the first coefficient.

In the $s$ coordinate put $G_\mu(s)=\gamma_5(s)D_\mu(s)$, where $D_\mu(s)=\sum_{n\ge1}c_n n^{-s}$ in the half-plane of absolute convergence and $c_n=a_n+i\mu b_n$. These periodic coefficients have mean zero, $|c_n|\le\sqrt{1+\kappa^2}<\sqrt2$ and $c_1=1-i\kappa\mu$, so $|c_1|\ge1$. For $\Re s\ge3$ the Dirichlet tail has modulus at most $\sqrt2/4$. Since $G_\mu(s)=\overline{G_\mu(1-\bar s)}$, its zeros lie in $|\Re s-1/2|\le5/2$. The theta kernel has conjugate values at opposite arguments and decays faster than every Gaussian. De Bruijn's strip theorem \cite[Theorem~13]{debruijn} keeps positive-time zeros within this strip and gives real-root preservation and a finite upper bound for the threshold.

At $s_0=1/2+iT$ with $T\to+\infty$, write
\[
 \alpha_5=(\log\gamma_5)'(s_0)
 =\tfrac12\log(5T/(2\pi))+i\pi/4+O(T^{-1}),\qquad m=\Re\alpha_5 .
\]
Reflection in the critical line gives the same splitting into $V(\delta)+\overline{V(-\bar\delta)}$. On $0\le u\le1$, partial summation of the periodic coefficients gives $D_\mu(s_0+u)=O(1+T)$ uniformly. On $1\le u\le t_-m/4$, its modulus is at most $\sqrt2\,\zeta(3/2)$, and the normalised Gaussian is $O(\exp(-c m^2))$ on both ranges for some $c>0$. On $t_-m/4\le u\le m^2$ one has $|D_\mu-c_1|\le\sqrt2(\zeta(1/2+t_-m/4)-1)=o(1)$. Stirling's formula permits replacement of $\gamma_5(s_0+u)/\gamma_5(s_0)$ by $e^{\alpha_5 u}(1+O(m^4/T))$ throughout $0\le u\le m^2$. For $u\ge m^2$ the exact ratio is bounded by $C e^{Cu}(T+u+2)^{u/2+1}$: use the gamma recurrence for the integer part of $u/2$ and the beta integral for the remaining shift $r\in(0,1)$, through $\Gamma(w+r)/\Gamma(w+1)=B(w+r,1-r)/\Gamma(1-r)$ at $w=(s_0+1)/2$. The Gaussian dominates since $\sup_{u\ge m^2}\log(T+u+2)/u\to0$.

Thus the same two-exponential comparison holds with $B=c_1\gamma_5(s_0)\exp(t\alpha_5^2/4)$ and $\alpha=\alpha_5$, uniformly on each fixed $\delta$ rectangle. The phase of $B$ shifts the horizontal edges of the count-one rectangles. Their relative clearances remain $1$ on those edges and at least $\tanh1$ on the vertical edges. Choose $|\Re\delta|\le3$ and $|\Im\delta|\le1$. All high zeros lie in the comparison strip, and reflection fixes the sole zero in each central rectangle. Negative heights follow from $P_\mu(t,-z)=P_{-\mu}(t,z)$.

\paragraph{Quantitative cutoffs at the DH peak heat.}
The Euler-product argument in \cite[Sect.~4, version~2]{dh} also sharpens the common strip for this pencil. In $\Re s>1$, for $|\mu|<1$, a zero requires
\[
 \frac{L(s,\chi)}{L(s,\bar\chi)}
 =-\frac{1-\mu}{1+\mu}\frac{1+i\kappa}{1-i\kappa}.
\]
The positive real prefactor leaves the target argument fixed. The published argument bound therefore excludes zeros for $\Re s\ge\sigma_h=1.1203624981833250618014589222646378428151$ throughout the open segment. The pure endpoints have Euler products. Reflection and de Bruijn contraction give the unconditional global upper bound $2(\sigma_h-1/2)^2<.77$.

For every $.24\le t\le.80$ all zeros with $|\Re z|\ge 1.4\cdot10^{12}$ are simple and real for every coefficient. For $|\mu|\le.185$ the cutoff is $2\cdot10^{11}$. Here is the quantitative comparison used by the supplementary verifier. Normalise the Dirichlet coefficients by $c_1$. Their moduli in residue classes $0,1,2,3,4$ modulo five are $0,1,c,c,1$, where $c^2=(\kappa^2+\mu^2)/(1+\kappa^2\mu^2)$. Write $\alpha=(\log\gamma_5)'(s_0)=m+in$, $p=tm/2$ and $s_0=1/2+iT$. In the two half-integrals the linearised gamma models have Gaussian centres $p\pm r$, $r=\Re(s-s_0)$. Divide the weighted sum of the two absolute Gaussian densities by the density centred at $p$. The ratio is
\[
       e^{-r^2/t}\frac{\cosh(2ur/t)}{\cosh(mr)}\le 1
       \qquad (|u|\le p).
\]
This estimate retains the smaller of the two waves near the critical line. On $0\le u\le .56$, the three-lines theorem on the strip $[-.06,1.06]$ bounds the normalised Dirichlet function by $C T^{.28-u/2}$, with $C$ the explicit boundary norm in the supplement. On $u\ge .56$ use the absolutely convergent residue-class sums and the trigamma bound for the error in linearising the gamma factor. Integrating the discrepancies against the densities, with four heat panels and outward rounding, bounds the error relative to the sum of the wave moduli by $.951$ for the whole segment and $.937$ on $|\mu|\le.185$ at their respective cutoffs.

The analytic comparison function and its component are
\[
 c_1M_t(s)+\bar c_1M_t(1-s),\qquad M_t(s)=\gamma_5(s)\exp\!\left(\tfrac{t}{4}((\log\gamma_5)'(s))^2\right).
\]
 The modulus of either unreflected term increases strictly in the real direction on the comparison strip. On the critical line its phase increases with $T$. Rectangles with sides $r=\pm5/8$ are bounded above and below by consecutive ordinates where the phase of $c_1M_t(s_0)$ is an integer multiple of $\pi$. The local two-wave model has relative clearance greater than $.999$ on the sides and one on the horizontal edges. The error in passing to the analytic comparison is less than $10^{-8}$ in relative units. Rouch\'e's theorem gives one zero, counted with multiplicity, in every high rectangle. Critical-line reflection makes it real in the wide variable. The explicit margin at the starting Gram ordinate and the two choices of coefficient bound are given in the DH certificate.

\paragraph{A shorter comparison at the particular heats.}
Let $\mathcal N_5=(5T/(2\pi))^{1/2}$, $\ell_5=\log \mathcal N_5$, $a=t/4$ and $F(w)=\tfrac12\operatorname{erfc}(-w/(2\sqrt{.1}))$. The smoothed approximate functional equation of \cite[Sect.~5, version~2]{dh} gives two sums multiplying the two gamma waves. Its nonleading terms contain the factor $e^{a\log^2 n}F(\alpha-i\pi/4-\log n)$ on the positive wave, with the reflected factor on the other. The conjugated coefficients in that sum have the same absolute bounds. With $r=\Re s-1/2$ the two coefficient majorants at $n$ combine, up to the explicit gamma errors, with ratio
\[
       \frac{\cosh((\ell_5-\log n)r)}{\cosh(\ell_5 r)}\le1\qquad(n\le \mathcal N_5^2).
\]
Beyond $\mathcal N_5^2$ the Gaussian tail of $F$ absorbs the excess. The supplement evaluates the coefficient sums by residue class, bounds the integrated infinite tail and re-evaluates the two contour errors at the actual heat. On $.24399\le t\le.24400$ the total relative errors are below $.971$ for $|\mu|\le.185$, $\mathcal N_5\ge43000$, and $.964$ for $|\mu|\le1$, $\mathcal N_5\ge160000$. Comparing on the same Gram rectangles gives the direct stationary-heat cutoffs $4.65\cdot10^9$ and $6.5\cdot10^{10}$ in the wide coordinate. A second calculation covers the adjoining finite ranges $28000\le \mathcal N_5\le43000$ and $121000\le \mathcal N_5\le160000$ by 28 and 19 geometric intervals. Bounding the Gaussian cutoff at the upper end of each interval and the Dirichlet decay at the lower end gives relative errors below $.993$ and $.994$. This lowers the respective wide cutoffs to $1.98\cdot10^9$ and $3.68\cdot10^{10}$.

For the restricted range a signed comparison extends the calculation down to $\mathcal N_5=18500$, giving $8.61\cdot10^8$ in the wide coordinate. On a horizontal Gram face rotate the two waves so that their leading sum has positive real part. Retain the first 128 arithmetic terms, writing $n=m2^k$ with $m$ odd. For a fixed $m$ the remaining dyadic phases are powers of one unit complex number. A 512-point circular grid with a derivative bound controls that phase between nodes. The odd-part phases for $m>1$ are charged by their moduli. The minimum horizontal and vertical clearances are greater than $.00528$ and $.2617$ on $18500\le \mathcal N_5\le21000$, and greater than $.0495$ and $.3023$ on $21000\le \mathcal N_5\le28000$. On horizontal faces both the true pencil and the model lie in the same open half-plane; on the vertical sides they lie in a common open disc excluding zero. Their straight-line homotopy therefore preserves the model's count.

The same two-wave calculation controls the full threshold at warmer heats. With $\mathcal N_5\ge99$ its Gram cells begin by $|\Re z|=24634.600$, inside the cylinder of Proposition~\ref{prop:regional}. This gives all-height bounds $.57,.61,.71$ on $|\mu|\le.185,.46,1$, respectively. A longer finite comparison improves each of these bounds:
\[
\begin{array}{c|ccc}
\text{coefficient range} & |\mu|\le.185 & |\mu|\le.46 & |\mu|\le1\\
\hline
\text{upper bound for } \Lambda_{\rm DH}(\mu) & .46 & .50 & .56 .
\end{array}
\]
At these three heats, respectively, the smoothed comparison with $\mathcal N_5\ge280$ gives simple real zeros for $|\Re z|\ge197043$. To complete the join, interval arithmetic encloses both components on the real axis at spacing $1/8$ up to $197060$. Local interpolation on 89 nodes bounds each function and its first derivative throughout each cell. At every mesh centre the sign tests exclude every real multiple zero for every weight in the designated interval. Reflection covers the opposite side. Start from the all-real midpoint and vary the weight at the fixed heat. The uniform simple-real tail bounds all exceptional zeros to a compact set; a first loss of reality in that set would require an excluded multiple zero. Thus the entire segment in each column is real at the indicated heat. All zeros there are simple, so positive-heat stability also gives strict inequality in each column.

\appendix

\section{The unheated abscissa at the Euler endpoint}
\label{sec:bare-asymptotic}
At heat zero, let $\beta(e)=\sup\{\operatorname{Re}s:Q_e(s)=0\}$, let $\varphi=(1+\sqrt5)/2$, and write $\ell_e=\log((1+e)/(1-e))$. The rightmost abscissa satisfies
\begin{equation}
 \lim_{e\uparrow1}\frac{1+e}{1-e}\bigl(\beta(e)-1\bigr)
 =\frac{L(1,\chi_{-15})}{L(1,\chi_{-3})L(1,\chi_5)}
 =\frac{3}{\log\varphi}.
 \label{eq:bare-law}
\end{equation}
More precisely, as $e\uparrow1$,
\begin{equation}
 e^{\ell_e}\bigl(\beta(e)-1\bigr)=\frac{3}{\log\varphi}
 \left(1-\frac{\pi^2}{2\ell_e}+O(\ell_e^{-2})\right).
 \label{eq:bare-correction}
\end{equation}
For the zero-free edge of Epstein zeta functions and related Euler products see \cite{bombmu,righetti}. In a parallel application to the prime zeta function, C\'aceres \cite{caceres} uses simultaneous prime phases to prove sharpness of its zero-free half-plane. Here the supporting direction depends on $e$.

\begin{proof}
Fix $-1<e<1$. For $\sigma>1$, the Dirichlet-series logarithm $E(s)=\log(A(s)/D(s))$, normalised at $+\infty$, has the expansion
\[
 E(s)=\sum_p 2k_p\operatorname{arctanh}(p^{-s}),\qquad
 k_p=\begin{cases}1&p=3,5,\\2&p\equiv2,8\pmod {15},\\0&\text{otherwise}.\end{cases}
\]
This follows by dividing the four Euler factors. Write $C(\sigma)$ for the sum of the compact sets $2k_p\operatorname{arctanh}\{|z|\le p^{-\sigma}\}$. Summability gives compactness and Hausdorff continuity. Each summand is convex, since for $f=\operatorname{arctanh}$ one has $\operatorname{Re}(1+zf''/f')=\operatorname{Re}((1+z^2)/(1-z^2))>0$. The full set is symmetric in both axes and strictly shrinks into its interior with increasing $\sigma$. As $\sigma\to\infty$ its diameter tends to zero. As $\sigma\downarrow1$ it contains discs of radii tending to infinity: each unscaled summand contains the disc of radius $\arctan(p^{-\sigma})$ by $|\tanh w|\le\tan|w|$, and the sum of those weighted radii differs from $E(\sigma)$ by $O(\sum_p p^{-3})$.

The target $-\ell_e+i\pi$ is therefore on the boundary at exactly one $\sigma>1$. This value is $\beta(e)$. Indeed the logarithm at an actual zero must equal $-\ell_e+(2j+1)i\pi$ for some integer $j$. If any such point lies in $C(\sigma)$ then $-\ell_e+i\pi$ lies in it by reflection and convexity. Conversely, at the boundary take a supporting line through $-\ell_e+i\pi$ and a decomposition of the target into summands. Each nonzero summand maximises that linear functional and is on its boundary. Hence the target is attained by a twisted sum with arguments $u_pp^{-\sigma}$, $|u_p|=1$. Rational independence of the logarithms of distinct primes gives the prescribed phases to arbitrary accuracy at arbitrarily large vertical shifts. Absolute convergence then gives a sequence of translates of $E$ converging locally uniformly on $\operatorname{Re}s>1$ to the twisted sum. Its coefficient at $2$ is nonzero. Applying Rouch\'e's theorem to the difference from $-\ell_e+i\pi$ on small circles about $\sigma$ gives zeros of $Q_e$ at arbitrarily large ordinates with real parts tending to $\sigma$.

Reflection in the imaginary axis carries the target for $e$ to that for $-e$. The prime-phase body is invariant under this reflection. Hence $\beta(-e)=\beta(e)>1$ on the open Euler-to-Euler segment.

Put $\mathcal M=E(\beta(e))$. Every point of $C(\beta(e))$ has modulus at most $\mathcal M$ by the positive-coefficient series for $\operatorname{arctanh}$. The boundary point $\ell_e+i\pi$ therefore gives $\ell_e\le\sqrt{\mathcal M^2-\pi^2}$. In particular $\mathcal M\to\infty$ and $\beta(e)\to1$ as $e\uparrow1$.

For the reverse estimate let $Z(\theta)\in C(\beta(e))$ be obtained by taking the same phase $e^{i\theta}$ at every prime. Uniformly for $\beta(e)>1$ and small real $\theta$,
\[
 \Im Z(\theta)=\mathcal M\sin\theta+O(|\theta|),\qquad
 \Re Z(\theta)=\mathcal M\cos\theta+O(\theta^2).
\]
Indeed the terms of degree one in the series cancel in $Z(\theta)-\mathcal M e^{i\theta}$.
For each odd $m\ge3$ the remaining differences of sines and cosines are bounded by
$(m-1)|\theta|$ and $(m^2-1)\theta^2/2$, respectively. After multiplication by
$2k_p p^{-m\beta(e)}/m$ the sums of these bounds converge uniformly, since
$p^{-\beta(e)}\le1/2$ and $\sum_p p^{-3}<\infty$.

Choose $\theta=\pi/\mathcal M+a/\mathcal M^2$ with a fixed sufficiently large $a>0$.
Then $\Im Z(\theta)>\pi$ for large $\mathcal M$ and
$\Re Z(\theta)=\mathcal M-\pi^2/(2\mathcal M)+O(\mathcal M^{-2})$.
By convexity and reflection, $C(\beta(e))$ contains the rectangle with
vertices $\pm\Re Z(\theta)\pm i\Im Z(\theta)$. Since $\ell_e+i\pi$ is on
the boundary, $\ell_e\ge\Re Z(\theta)$. Combining this with the upper
bound for $\ell_e$ yields $\mathcal M=\ell_e+\pi^2/(2\ell_e)+O(\ell_e^{-2})$.
If $\mathcal R$ is the residue of $A/D$ at one, then
$e^{\mathcal M}=\mathcal R/(\beta(e)-1)+O(1)$. Hence
$e^{\ell_e}(\beta(e)-1)=\mathcal R(1-\pi^2/(2\ell_e)+O(\ell_e^{-2}))$.

Finally $L(1,\chi_{-15})=2\pi/\sqrt{15}$, $L(1,\chi_{-3})=\pi/(3\sqrt3)$ and $L(1,\chi_5)=2\log\varphi/\sqrt5$, by the quadratic class-number formulas (the negative discriminants have class numbers two and one, respectively).
\end{proof}

\section{Verification records and their scope}\label{app:records}
The table identifies the records needed to pass from a local double
zero to a threshold for the entire zero set. Here Q denotes the
discriminant $-15$ family certificate bank, D the DH local and regional
archive, and G the DH global archive. Paths in Q are relative to
\texttt{stages/}. The small Q arithmetic supplement independently
recomputes the local events and checks gap arithmetic. All four archives
include a manifest. Manifest verification checks the integrity of the distributed
inputs. Replaying stored enclosures and regenerating the original
Fourier rows are distinct operations.
\begin{center}
\footnotesize
\begin{tabular}{@{}p{.26\linewidth}p{.67\linewidth}@{}}
\toprule
Conclusion & Certificate and proof step\\
\midrule
Epstein initial slope and first peak &
The Epstein endpoint theorem \cite{q15} and its appendices in Q,
\texttt{peak\_checks/}; Q, \texttt{maximum/} (fold, boundary comparisons
and integer edge). The arithmetic supplement checks the local jets.\\[3pt]
First $-15$ switch and second peak &
Q, \texttt{last\_pair/}, \texttt{first\_change/} and
\texttt{right/}. Local fold contractions give the crossing and stationary
point; the signed central panels, anchors and exterior comparisons
establish their priority.\\[3pt]
Descending $-15$ threshold through $.122$ &
Q, \texttt{entering/}, \texttt{c0164/}, \texttt{c01/}--\texttt{c05/}.
Argument counts, matched signed gaps, the inner cylinder and the
exterior ray exhaust all heights. Includes the $e=1$ upper bound.\\[3pt]
Later $-15$ crossing &
Q, \texttt{crossing/precision/}, \texttt{c05/annulus88/} and
\texttt{c05/remaining\_region.json}. Four-equation contraction and fixed
cylinder count. The last file specifies the residual exterior.\\[3pt]
DH midpoint and stationary branch &
Midpoint priority in \cite{dh}; D, \texttt{dh\_sign\_proof.md},
\texttt{dh\_offcentre\_proof.md}, \texttt{dh\_connection\_proof.md}.
The sign of the odd component gives the corner slope. Contraction and
continuation isolate the stationary common zero.\\[3pt]
DH regional priority and switch &
D, \texttt{gwidefirst/}, \texttt{gmillion/},
\texttt{gmillionwall/}. Count at the midpoint, alternating real
witnesses, zero-free walls and axis exclusions identify the active
pairs inside the stated cylinders.\\[3pt]
DH maximum on $[-1,1]$ &
G, \texttt{counts/short\_count.json}, \texttt{physical/fullfine/} and
\texttt{joint\_tail/}. Finite boundary winding, signed Gram values and
the infinite continuation join the regional count. The longer
restricted run in \texttt{physical/} checks the peak weights separately.\\[3pt]
DH first switch at all heights on $|\mu|\le.46$ &
G, \texttt{first\_switch/}: \texttt{counts/}, \texttt{physical/} and
\texttt{tail/}. The cold band, repairs and infinite comparison close
the exterior. The file \texttt{tail/endpoint.json} refines the branch
value at the outer coefficient.\\[3pt]
Two further branches and the central Euler landing &
Journal supplement, \texttt{branches/}: ordinary continuation, stationary
common zero, the zero-heat event and interval bisection at the origin.\\[3pt]
Rational heat for the pure quartic characters &
Journal supplement, \texttt{endpoints/}: midpoint cylinder counts, pure
endpoint sign changes and the finite Gram band at $487993/2000000$;
G, \texttt{joint\_tail/} for the uniform infinite continuation.\\
\bottomrule
\end{tabular}
\end{center}
For Q, \texttt{warm.py}, \texttt{intermediate.py} and
\texttt{verify.py --cold} implement the successive comparison stages.
The scope of native regeneration, including the sampled raw panels in
the final mesh extension, is recorded in
\texttt{c05/receipt/verification\_scope.json}. As an example, the
$-15$ entering mesh uses ten spectral interpolation nodes, spatial
step $1/32$ and at most 22 explicit radix-two stages. Its sequential
bin-rounding factor is below $5.2\,10^{-10}$; it reserves
$2\,10^{-7}$ times the absolute frozen coefficient mass for rounding
and conversion, with an additional absolute $10^{-6}$ deduction.
The frequency-snapping phase allowance is $.000201$ times the
absolute mass. Bounds for the other Q meshes are given with their
individual stages. The DH binary64 error budget is given in the text
at the finite sign comparison. G, \texttt{verify\_receipts.py}, checks
the manifests and stage joins. The separate direct evaluations in G
test the Fourier implementation at selected ordinates; the continuum
proof uses the interpolation and analytic estimates.

\subsection{Finite counts}\label{app:census}
At the DH peak heat, the reference positive-half counts at the midpoint
are $16\,323$ in the cylinder of radius $24\,999.1875$ and $161\,038$ in
the cylinder of radius $197\,052.625$. The latter has $322\,076$ zeros
on both halves together, counted with multiplicity. For each row below,
alternating signs at the same points at both ends of each closed
parameter subinterval give the indicated lower bound throughout it.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
$|\mu|$ & Heat & Parameter subintervals & Distinct real zeros, at least\\
\midrule
$[0,.012]$&$.226$&3&$322\,072$\\
$[.01,.35]$&$.23$&34&$322\,074$\\
$[.35,.40]$&$.222$&5&$322\,074$\\
$[.40,.44]$&$.216$&4&$322\,074$\\
$[.44,.45]$&$.213$&5&$322\,074$\\
$[.45,.456]$&$.2121$&6&$322\,074$\\
$[.456,.46]$&$.2112$&4&$322\,072$\\
\bottomrule\end{tabular}\end{center}
The next table counts positive conventional ordinates for each fixed
parameter in the stated range. For the first two rows $h$ is the
stationary DH heat. The wall winding gives $b-a$ zeros counted with
multiplicity; the alternating signs produce that many distinct real
zeros. The last column counts closed cells in the sampled ordinate
$Y=T+t\pi/8$ for each tested vertex function.
\begin{center}\small
\begin{tabular}{@{}llrrrr@{}}\toprule
Heat & $|\mu|$ & First index $a$ & Last index $b$ & $b-a$ & $Y$-cells\\
\midrule
$h$ & $\le1$ & $946\,476$ & $133\,164\,417$ & $132\,217\,941$ & $406\,323\,200$\\
$h$ & $\le.185$ & $946\,476$ & $1\,277\,965\,503$ & $1\,277\,019\,027$ & $1\,720\,008\,704$\\
$.2114$ & $\le.46$ & $160\,998$ & $1\,350\,456\,858$ & $1\,350\,295\,860$ & $3\,637\,248\,000$\\
\bottomrule\end{tabular}\end{center}
The rows use four, two and four vertex functions respectively.
The first two clearances exceed $.02203$ and $.01056$ in the signed
Gram normalisation. In the cold run, $1526$ inconclusive vertex-cell
tests reduce to $70$ possible Gram indices. Direct enclosures on $189$
closed parameter panels give clearance greater than $.001816$ at their
natural Gram points. An independent calculation gives one ordered
dyadic witness for each index with clearance greater than $.1252$ in
the displaced-point normalisation.

The peak-heat DH exclusions use 81,040 terminal intervals below $25000$ and 299,970 on the next interval through $100000$. The supplementary warm comparison through $197060$ tests 1,576,481 centres at each heat. For discriminant $-15$, the two finite ranges to the right of the low rectangle on the second descent contain 120 and 145431 simple unmarked zeros, respectively. The final middle band starts at wall index
$4\,801\,501$. At the join, replacing the upper index $657\,970\,126$
by $702\,958\,620$ adds $44\,988\,494$ occupied gaps to the original
$653\,168\,625$, giving $698\,157\,119$. At the later regional tie the
positive half of the cylinder of radius $41\,600\,003/16$ contains
$5\,211\,440$ simple zeros and two ordinary double zeros, hence
$5\,211\,444$ positive zeros counted with multiplicity.
\subsection{The pure-character count at rational heat}\label{app:end-count}
The following counts use the two gauges $e^{.39238x}$ and $e^{.39264x}$
on consecutive real intervals. The first row counts the midpoint exactly
at the peak heat. The other rows count disjoint sign changes at
$t_{\rm rat}=487993/2000000$.
\begin{center}
\begin{tabular}{@{}lrrr@{}}\toprule
Function & $[0,197060]$ & $[197060,999997.375]$ & Total on $x>0$\\ \midrule
$E(h,\cdot)$ & 161045 & 785441 & 946486\\
$(E+O)(t_{\rm rat},\cdot)$ & 161044 & 785442 & 946486\\
$(E-O)(t_{\rm rat},\cdot)$ & 161045 & 785441 & 946486\\ \bottomrule
\end{tabular}
\end{center}
Both endpoint counts on the whole cylinder are consequently at least
$1892972$, its total multiplicity. Here is one way to reproduce the signs
directly from the peak-heat tables. For either component $f$ write
$G_h(x)=e^{\eta x}f(h,x)$, and put $\delta=h-t_{\rm rat}$.
Gaussian convolution gives, for a standard normal variable $Z_0$,
\[
 G_{t_{\rm rat}}(x)=e^{\eta^2\delta}
  \mathbb E\,G_h(x-2\eta\delta+\sqrt{2\delta}\,Z_0).
\]
The reference samples have mesh $1/8$ and enclosures
$(m-2,m+2)2^{-b}$ with integers $m,b$. In mesh units the Gaussian shift
$V$ has $|\mathbb EV|<1.02\,10^{-7}$, $\mathbb EV^2<2.1\,10^{-6}$ and
$\Pr(|V|>1/16)<10^{-120}$. For each 89-node interpolation block take
$B=\max |m|+2$. Direct rational bounds on the sums of the absolute first
and second derivatives of its cardinal polynomials on $[-1/2,1/2]$ give
$15$ and $40$, respectively. At each of the four offsets
$-1/4,0,1/4,7/16$ a Taylor estimate of the expectation thus costs at most
$45\,10^{-6}B$ in the dyadic sample units on $|V|\le1/16$.
The uniform shifted-kernel bound $10^{11}$ controls the Gaussian tail.
The verifier includes the interpolation remainder below $10^{-38}$ in
physical units, the uncertainty in each input and the integer rounding.
The positive Gaussian prefactor leaves every sign unchanged. As a second check, fresh directed theta transforms at the exact rational heat give the same four endpoint counts on the two intervals. Those transforms use separate contour shifts and fresh samples for each gauge.

\section*{Verification and data availability}
The original release of the discriminant $-15$ manuscript, its two proof archives and reader guide is \href{https://doi.org/10.5281/zenodo.24920525}{doi:10.5281/zenodo.24920525}. The accompanying local and regional DH certificate is version 1.2.0. The all-ordinate DH certificate is version 1.3.0. The journal supplement supplies the further branch and endpoint verifiers. The reader guide lists the archives. The complete package gives their checksums in \texttt{SHA256SUMS.txt}, and the archive READMEs give the replay instructions. Appendix~\ref{app:records} maps the assertions to the records.

In the compact arithmetic archive, run \texttt{python check.py} with assertions
enabled to rebuild the initial integer witness and verify the rational comparisons,
signs and zero counts from the supplied enclosures. With \texttt{python-flint 0.9.0},
\texttt{python check.py --local} also regenerates the local peaks and crossings,
zero ranks and midpoint witness. A second quadrature, using Dirichlet convolutions,
checks the two peaks, first corner and midpoint. The archive also tests the physical
normalisation and the unheated residue in Appendix~\ref{sec:bare-asymptotic}.

The proof-to-source table in the full certificate bank's \texttt{README.md} identifies
the inputs to the all-height comparisons, including reality at the flanking coefficients
in the midpoint example. Its warm, intermediate and cold checks reach heat $0.122$.
The replay guide distinguishes deductions from stored enclosures from regeneration
of the underlying Fourier data. The file \texttt{stages/c05/remaining\_region.json}
lists the real-contact and complex-witness cutoffs for the thirteen colder slabs.

The original release cited \cite{alpoge,sutherland} in its endpoint discussion. Here the zero-heat conclusions are stated conditionally.

\paragraph{Acknowledgement.}
The author thanks Pedro J. C\'aceres for checking the passage from polynomial heat flows to the full flow in Theorem~8.4 of the Davenport--Heilbronn paper \cite{dh}. His comments helped clarify the argument in Section~\ref{sec:contraction}.

\paragraph{Computational assistance.}
The work used AI assistance for mathematical development, software, verification and manuscript preparation. The sign-window argument and the reflected DH pencil arose in a review using Claude. The affine arguments, branch continuations, and finite and infinite comparisons are given with their hypotheses and verification records. The short review route, the full certificate bank and their recorded checks are supplied alongside the paper.

\end{document}